\documentclass[12pt,a4paper]{article}
\usepackage[textwidth=142mm,textheight=221mm,headheight=16pt,headsep=8mm,footskip=13mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz,fancyhdr,booktabs}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{23,54,83}
\definecolor{sea}{RGB}{0,99,95}
\definecolor{rust}{RGB}{164,64,29}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Square-Root Chromatic Gap for Paths and Odd Cycles},
pdfauthor={David Ganz},pdfsubject={Local tests, disjoint spans and fractional colouring},
pdfkeywords={Chromatic number, odd cycles, path colour problem, Hamiltonicity, locally testable codes, fractional colouring}}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}

\newcommand{\C}{\mathcal C}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cT}{\mathcal T}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\cf}{\chi_{\mathrm f}}

\newcommand{\Ham}{d_{\mathrm H}}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\I}{\mathcal I}
\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doin}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[2]
\pdftrailerid{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The Square-Root Chromatic Gap\\[3pt]for Paths and Odd Cycles\par}
\medskip
{\large\color{sea}Local tests, disjoint spans and fractional colouring\par}
\medskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}

\begin{abstract}
How much chromatic number can be lost by restricting a graph to the vertices of a single path? For graphs of order at most $N$, the maximum loss is of order $\sqrt N$. The same holds for restriction to an odd cycle, answering both parts of Question~6.4 of Chen. For the odd-cycle loss $d$ we prove $3d^2\le14N$.

More generally, the least order needed for a loss of $d$ colours on the union of any $h$ vertex-disjoint paths is of order $d^2+dh$. The estimate holds also for disjoint odd cycles when $d\ge3$. All edges between the chosen paths or cycles count. We show that at most $3\alpha(G)$ disjoint odd cycles suffice to leave a bipartite remainder, where $\alpha(G)$ is the independence number.

The construction uses local checks of a binary word. Few colours beyond a fixed palette force the choices in a colouring to be close to a word passing every check. A separate clique for each such word defeats a global colouring. Every allowed union misses a clique, which supplies the word for a local colouring. In the same examples the $b$-fold chromatic number equals $b$ times the clique number for every $b\ge2$.
\end{abstract}

\tableofcontents

\section{Chromatic number on a span}\label{sec:intro}

Let $G$ be a finite simple graph. A path $P$ in $G$ can have chords. We ask for the chromatic number of $G[V(P)]$, so every chord can affect the answer. Write
\[
 \pi(G)=\max_P\chi(G[V(P)]),\qquad
 \psi(G)=\max_C\chi(G[V(C)]),
\]
where $P$ ranges over simple paths and $C$ over odd cycles. A single vertex is a path, and empty maxima and the chromatic number of an empty graph are zero. Deleting a cycle edge gives a path on the same vertices, so
\[
                 \psi(G)\le\pi(G)\le\chi(G).
\]
Both inequalities may be strict. On a complete graph of even order at least four the first difference is one. The second difference can grow on the scale of the square root of the order, even when the first difference vanishes.

\subsection{Two questions about the loss}

Erd\H{o}s and Hajnal asked if a bound on $\psi(G)$ bounds $\chi(G)$, independently of the order of the graph. The question appears in Gy\'arf\'as \cite{fruit} and as Problem~640 in Bloom's catalogue \cite{bloom}. Gy\'arf\'as also asked for bounded chromatic number under the hypothesis $\pi(G)\le3$. These questions belong to the study of $\chi$-boundedness \cite{gyarfas,survey}. The dependence on the order of $G$ is essential to a different question, posed by Chen \cite[Question~6.4]{chen}. Define
\[
       F_\lambda(N)=\max_{|V(G)|\le N}\bigl(\chi(G)-\lambda(G)\bigr).
\]
Is $F_\psi(N)=N^{1/2-o(1)}$? More strongly, is it of order $\sqrt N$?

\begin{main}\label{main:gap}
There is an absolute $c>0$ such that for all sufficiently large integers $N$,
\[
       c\sqrt N\le F_\pi(N)\le F_\psi(N)\le\sqrt{14N/3}.
\]
The lower bound holds on connected graphs with $\omega=\psi=\pi$, where $\omega$ denotes the clique number.
\end{main}

This gives the stronger of the two growth assertions asked for by Chen. The parameters $\psi$ and $\pi$ grow in the examples. The questions with bounded span remain open here.

A first order-dependent estimate, due to Randerath and Schiermeyer \cite{rs}, bounds the chromatic number in terms of the path span and a logarithmic factor in the order. Cameron and Clow \cite{cc} give for every $r\ge6$ examples with path span at most $r$ and chromatic number at least $\lfloor3r/2\rfloor-1$. They also investigate graphs defined by a forbidden induced subgraph on which the path span equals, or nearly equals, the chromatic number.

Chen \cite[Theorems~1.2 and~1.3]{chen} proved
\[
             N^{1/6-o(1)}\le F_\psi(N)<\sqrt{6N}.
\]
Chen's lower construction uses a clique of palette colours, binary choices among them and a clique for every word of a covering code. The upper argument connects the span defect to the independence number and then removes large independent sets. Both ideas are used below. We change the set of choices that a global colouring can make and use information about the vertices outside a longest cycle in the upper bound.

\subsection{Several paths and cycles}

For an integer $h\ge1$ define
\begin{equation}\label{eq:packing}
 \pi_h(G)=\max_{\cQ}\chi\left(G\left[\bigcup_{Q\in\cQ}V(Q)\right]\right),
\end{equation}
where $\cQ$ ranges over families of at most $h$ pairwise vertex-disjoint paths. Define $\psi_h$ in the same way with odd cycles. All edges with ends on different members of $\cQ$ are present in the induced graph. The path family in \eqref{eq:packing} can equivalently be viewed as a spanning linear forest on the selected set, with at most $h$ components.

For a parameter $\lambda$ and a positive integer $d$ put
\[
 M_\lambda(d)=\min\{|V(G)|:\chi(G)-\lambda(G)\ge d\}
\]
with the convention that a minimum over the empty set is infinite. The equivalence $F_\lambda(N)\ge d$ if and only if $N\ge M_\lambda(d)$ lets us keep track of small integer losses.

\begin{main}\label{main:packing}
There are positive absolute constants $c,C$ with the following properties for all $h\ge1$.
\begin{enumerate}
\item For all integers $d\ge1$,
\[
       c(d^2+dh)\le M_{\pi_h}(d)\le C(d^2+dh).
\]
\item For all integers $d\ge3$,
\[
       c(d^2+dh)\le M_{\psi_h}(d)\le C(d^2+dh).
\]
For $d=1,2$ the minimum in the second assertion is $d$.
\end{enumerate}
For every $d,h\ge1$ a single connected graph of order at most $C(d^2+dh)$ satisfies
\begin{equation}\label{eq:coincide}
 \psi(G)=\pi_h(G)=\omega(G)=\chi(G)-d.
\end{equation}
\end{main}

The two small exceptions arise from graphs with no odd cycle. The change from quadratic to linear dependence on $d$ at $h$ of order $d$ reflects two different restrictions. Few vertices force a single path to see most of the chromatic number. A large supply of disjoint paths lets us cover the graph after discarding a small number of colour classes. For odd cycles the latter step requires a covering argument that permits a bipartite remainder.

\subsection{Multiple colours per vertex}

For $b\ge1$, a $b$-fold colouring gives every vertex a set of $b$ colours and gives adjacent vertices disjoint sets. Write $\chi_b(G)$ for the least size of a common colour set, and $\cf(G)$ for the fractional chromatic number. We recall the relevant definitions in Section~\ref{sec:multiple}.

\begin{main}\label{main:multiple}
One may require in Theorem~\ref{main:packing}, simultaneously with \eqref{eq:coincide},
\[
                  \chi_b(G)=b\,\omega(G)\qquad(b\ge2).
\]
In particular $\cf(G)=\omega(G)$.
\end{main}

For example, there are graphs whose chromatic number exceeds the clique number by a positive constant times the square root of the order, and in which giving each vertex two colours already achieves the fractional optimum. The whole gap persists on allowing order $\sqrt N$ disjoint paths. In these graphs the equality for two colours has a direct interpretation. We use two very different choices of the colouring of a small central subgraph. For each attached clique at least one of the choices releases enough colours. Which choice works can depend on the clique.

\subsection{Further results and organization}

Sections~\ref{sec:cycle} and \ref{sec:account} prove the upper estimate by retaining a bound on the odd-cycle span throughout the deletion of independent sets. Sections~\ref{sec:dfs} and \ref{sec:residue} give disjoint cycles of length one modulo a prescribed integer, with a colourable remainder, and derive lower bounds on the order of witnesses.

Sections~\ref{sec:test}--\ref{sec:graph} develop the local tests and their transfer to graph colourings. Section~\ref{sec:calibration} chooses the scales and proves Theorems~\ref{main:gap} and~\ref{main:packing}. Section~\ref{sec:multiple} proves Theorem~\ref{main:multiple}. We then treat the number of edges, larger classes of spanning subgraphs, the effect of repeated visits, and bounds that depend on the span itself. In particular, if every vertex may occur at most $b$ times in total on $h$ walks, a loss of $d$ requires order $\Theta_A(bd^2+dh)$ whenever $b\le\exp(Ad)$ for a fixed $A>0$. The full exponential range uses a second construction in Section~\ref{sec:short}, with several markers sharing a pair of colours. We conclude with a comparison of two uses of binary codes and questions concerning the leading constants.

Throughout, $n=|V(G)|$, $\alpha(G)$ is the largest size of an independent set and $\kappa(G)$ is the vertex connectivity, with $\kappa(K_n)=n-1$ for $n>0$. A $k$-connected graph has at least $k+1$ vertices and remains connected upon deletion of fewer than $k$ vertices. All logarithms are natural unless the base is indicated.

\section{The vertices outside a longest cycle}\label{sec:cycle}

We start with an inequality for a single graph. The chromatic number of an induced subgraph is at most the sum of the chromatic numbers of its parts in any vertex partition. The same observation will be used in the opposite direction. After deleting a span of controlled chromatic number, we still know how many colours some component must need.

\subsection{A cycle of either parity}

\begin{lem}\label{lem:even}
Let $C$ be any cycle in $G$. Then
\[
                        \chi(G[V(C)])\le\psi(G)+2.
\]
If $C$ is even and its span is not bipartite, it contains the vertices of an odd cycle whose complement in $V(C)$ induces a bipartite graph.
\end{lem}

\begin{proof}
Only even cycles require an argument. Colour the vertices alternately round $C$. If this gives a proper colouring of the span, the first assertion follows. Otherwise there is a chord with ends of the same colour. Among all such chords and the two arcs between the ends of each, choose a shortest arc. Its length is even. The other arc together with the chord forms an odd cycle $C'$.

The vertices of $C$ omitted by $C'$ are internal to the chosen arc. No two with the same alternating colour are adjacent. They would give a shorter arc of the required kind. Thus the alternating colours work on all the omitted vertices, and two fresh colours suffice in addition to the colours on $V(C')$.
\end{proof}

The estimate with $\psi(G)+1$ would fail on a chordless even cycle in a bipartite graph. In using the lemma we need the bound on the entire cycle span. A long odd cycle inside it need not have the same chromatic number.

\subsection{Successors on a longest cycle}

The next argument is the usual mechanism of the Chv\'atal--Erd\H{o}s Hamiltonicity theorem \cite{ce}. We record the size of an independent set that can be added to an independent set in an omitted component.

\begin{lem}\label{lem:succ}
Suppose $H$ is $s$-connected with $s\ge2$, and $C$ is a longest cycle in $H$. For each component $D$ of $H-V(C)$,
\[
                          \alpha(H)\ge s+\alpha(D).
\]
In particular $H$ has a Hamilton cycle if $\alpha(H)\le s$.
\end{lem}

\begin{proof}
A graph of minimum degree at least two contains a cycle, as can be seen at an endpoint of a longest path. Orient $C$, and let $A$ be the set of its vertices with neighbours in $D$. For $x\in A$ use $x^+$ for its successor. Two consecutive vertices cannot be in $A$, since their common cycle edge could be replaced by a path through $D$. Thus the successors have no neighbours in $D$. The set $V(C)\setminus A$ is nonempty, and removing $A$ separates it from $D$, so $|A|\ge s$.

For distinct $x,y\in A$ suppose $x^+y^+$ is an edge. Join $x$ to $y$ through $D$, using at least one internal vertex there. Follow $C$ backwards from $y$ to $x^+$, take the supposed edge and continue forward from $y^+$ to $x$. This would give a cycle containing all of $C$ and at least one more vertex. The successors are therefore independent. They may be combined with a maximum independent set of $D$.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=.91,thick,every node/.style={font=\small}]
\coordinate (x) at (145:2.05);
\coordinate (xp) at (105:2.05);
\coordinate (y) at (30:2.05);
\coordinate (yp) at (-10:2.05);
\draw[ink] (xp) arc(105:30:2.05);
\draw[ink] (yp) arc(-10:-215:2.05);
\draw[gray,densely dashed] (x) arc(145:105:2.05) (y) arc(30:-10:2.05);
\draw[sea,very thick] (x)--(-.65,2.9)--(.6,2.9)--(y);
\fill[sea](-.65,2.9)circle(2.2pt)(.6,2.9)circle(2.2pt);
\node[above,sea] at (0,2.9){through $D$};
\draw[rust,very thick] (xp)--(yp);
\node[rust] at (-.5,.15){$C$};
\foreach \id/\pos/\lab in {x/left/x,xp/above right/x^+,y/right/y,yp/right/y^+}{
 \fill[ink] (\id) circle(2.4pt) node[\pos] {$\lab$};}
\begin{scope}[xshift=7cm]
\draw[ink] (0,0) circle (2.05);
\draw[ink] (0,0) ellipse (1.05 and .52);
\node[ink]at(0,0){$D$};
\foreach \t in {30,145,240}{
 \draw[ink!60] (\t:2.05)--(\t:1.1 and .5);
 \fill[ink] (\t:2.05) circle(2.6pt);
 \fill[sea] (\t-35:2.05) circle(3pt);}
\node[sea,align=center]at(0,2.88){independent\\successors};
\end{scope}
\end{tikzpicture}
\caption{On the left, the edge between two successors would close a longer cycle after deletion of the dashed edges. On the right, the successors can be used together with any independent set in the component.}
\label{fig:succ}
\end{figure}

\subsection{The connectivity input}

For $k\ge1$ and $m\ge2$ let $g(k,m)$ denote the least chromatic threshold forcing a $(k+1)$-connected subgraph of chromatic number at least $m$. The history of this problem includes Thomassen's conjecture \cite{thom}, bounds of Alon, Kleitman, Thomassen, Saks and Seymour \cite{ak}, and work on decomposition and isolation of highly connected induced subgraphs \cite{cpst,ptt}. Gir\~ao and Narayanan \cite{gn} obtained a linear bound in the diagonal problem. Nguyen \cite{nguyen} gave a general estimate with the term $m+2k-2$ and a second term $\lceil49k/16\rceil$. We use the following sharpening.

\begin{thm}[Polavarapu {\cite[Theorem~1.2]{pol}}]\label{thm:conn}
For $k\ge1$ and $m\ge2$,
\[
                 g(k,m)\le\max\{m+2k-2,3k+1\}.
\]
\end{thm}

On passing from the supplied subgraph to the induced graph on its vertices, both the connectivity and chromatic number are preserved or increased. We will always make this passage. The numerical coefficient $14/3$ below uses Theorem~\ref{thm:conn}. For the square-root order alone, the same strategy works with the published bound of Nguyen. Indeed, once $\chi(G)\ge4\alpha(G)+1$ one can take $k=\alpha(G)$ in either estimate.

\subsection{Using a fixed upper bound on the span}

Fix a real number $p\ge0$ such that $\psi(G)\le p$. We allow slack here so that the same $p$ can be used on induced subgraphs. For $t\ge0$ define
\[
        A_1(t,p)=\min\left\{\frac t2,\frac{t+p}{3}\right\}.
\]
For an arbitrary real $x$ let $x_+=\max\{x,0\}$.

\begin{lem}\label{lem:chen}
If $Q=\chi(G)$ and $a=\alpha(G)$, then
\[
                  a\ge A_1((Q-p)_+,p).
\]
More precisely, if $G$ is nonempty and $Q\ge3a+1$, then $Q-p\le2a-1$.
\end{lem}

\begin{proof}
This is the two-case estimate in Chen \cite[Lemma~3.4]{chen}, keeping the stronger conclusion of the high-chromatic case. If $Q\le p$ the assertion is immediate. If $Q\le3a$ then $a\ge Q/3$.

Suppose $Q\ge3a+1$ and $G$ is nonempty. Apply Theorem~\ref{thm:conn} with $k=a$ and $m=Q-2a+2$. The resulting induced graph $H$ has connectivity at least $a+1$ and chromatic number at least $m$. By Lemma~\ref{lem:succ} it has a Hamilton cycle. For odd order this gives $p\ge m$. For even order delete one vertex. The new graph has connectivity at least $a$, independence number at most $a$, and chromatic number at least $m-1\ge3$. If $a\ge2$, Lemma~\ref{lem:succ} gives a Hamilton cycle of odd length. For $a=1$ the graph is complete and the same conclusion holds. Thus $p\ge m-1$, as claimed.
\end{proof}

The first alternative $a\ge Q/3$ loses information when $Q$ is moderately larger than $2a$. We make a second application of the estimate, now on a component outside the cycle. Throughout this argument the bound $p$ remains unchanged.

\begin{prop}\label{prop:A}
If $Q\ge p$ and $\psi(G)\le p$, put $t=Q-p$. Then $\alpha(G)\ge A(t,p)$, where
\begin{equation}\label{eq:A}
 A(t,p)=
 \begin{cases}
 t/2&0\le t\le 2p,\\
 (t+p)/3&2p\le t\le5p,\\
 (t-p)/2&5p\le t\le11p,\\
 (4t+p)/9&t\ge11p .
 \end{cases}
\end{equation}
\end{prop}

\begin{proof}
The formulas agree at the three common endpoints, also when $p=0$. Always $A(t,p)\le t/2$. If $Q\ge3a+1$, with $a=\alpha(G)>0$, we are done by Lemma~\ref{lem:chen}. If $Q\le3$, then $Q=0$ is immediate and $Q=1,2$ use $a\ge1$. A graph with $Q=3$ contains an odd cycle and hence $p\ge3$.

Take $4\le Q\le3a$. Choose
\[
                 k=\floor{(Q-1)/3}.
\]
Then $k\ge1$, $3k+1\le Q$ and $k+1\ge Q/3$. Theorem~\ref{thm:conn}, with $m=Q-2k+2$, gives an induced $(k+1)$-connected graph $H$ of chromatic number at least $m$. Choose a longest cycle $C$ in $H$. Its span costs at most $p+2$ colours by Lemma~\ref{lem:even}. If $t\le2k$, then $a\ge k+1\ge t/2$.

Otherwise the graph outside the cycle has chromatic number at least
\[
                        Q-2k+2-(p+2)=t-2k>0.
\]
Some component $D$ there has chromatic number at least $t-2k$. By Lemmas~\ref{lem:succ} and~\ref{lem:chen},
\begin{align*}
 a&\ge k+1+\alpha(D)\\
  &\ge k+1+
     \min\left\{\frac{(t-2k-p)_+}{2},\frac{t-2k}{3}\right\}\\
  &\ge \min\left\{\frac{t-p}{2},\frac{4t+p}{9}\right\}.
\end{align*}
For the middle line, if $t-2k\le p$ the minimum is zero. Otherwise use monotonicity of $A_1$ in its first argument. The last line uses $k+1\ge(t+p)/3$.

We also have $a\ge(t+p)/3$ in the current case. Combining the bounds gives
\[
 a\ge\min\left\{\frac t2,\,
   \max\left\{\frac{t+p}{3},
      \min\left\{\frac{t-p}{2},\frac{4t+p}{9}\right\}\right\}\right\}.
\]
The right side is \eqref{eq:A}. In particular the last change occurs when $(t-p)/2=(4t+p)/9$, that is, $t=11p$.
\end{proof}

The role of the successors is quantitative. Even when they do not force a spanning cycle, they reserve $k+1$ independent vertices before any estimate on $D$ is made. Charging only the loss of $p+2$ colours on the cycle and neglecting these vertices would give a weaker bound.

\section{Accounting for colour classes}\label{sec:account}

\subsection{The area under the independence bound}

Let $p\ge\psi(G)$ be an integer and put $d=\chi(G)-p\ge0$. Remove a maximum independent set $I_0$ from $G=G_0$, then a maximum independent set $I_1$ from $G_1=G_0-I_0$, and continue for $d$ steps. We have
\[
              \chi(G_i)\ge p+d-i,\qquad \psi(G_i)\le p.
\]
The first inequality uses the $i$ colour classes already removed. In particular all required sets exist. The function $A(t,p)$ is increasing in $t$ with all slopes at least $1/3$. Consequently
\begin{equation}\label{eq:sumA}
 n\ge |V(G_d)|+\sum_{j=1}^d A(j,p)
 \ge p+\frac{d}{6}+\int_0^d A(t,p)\,dt .
\end{equation}
Indeed $|V(G_d)|\ge\chi(G_d)\ge p$. On each unit interval $[j-1,j]$ the difference $A(j,p)-A(t,p)$ is at least $(j-t)/3$.

\begin{lem}\label{lem:area}
For $d>0$ write $x=p/d$. Then
\[
 \int_0^d A(t,p)\,dt=d^2\,J(x),\qquad
 J(x)=
 \begin{cases}
  (4+2x-29x^2)/18&0\le x\le1/11,\\
  (1-2x+7x^2)/4&1/11\le x\le1/5,\\
  (1+2x-2x^2)/6&1/5\le x\le1/2,\\
  1/4&x\ge1/2 .
 \end{cases}
\]
The minimum is $3/14$, attained only at $x=1/7$.
\end{lem}

\begin{proof}
Homogeneity reduces the integration to $d=1$. The integrals up to $2x,5x,11x$ are respectively
\[
               x^2,\qquad \frac{11}2 x^2,\qquad \frac{53}2 x^2.
\]
For instance the integral between $5x$ and $11x$ is the length $6x$ times the mean of $2x$ and $5x$. Add the integral of the last applicable affine piece up to one to obtain the display. The middle quadratic on $[1/11,1/5]$ is
\[
                     \frac3{14}+\frac74(x-1/7)^2 .
\]
The first and third pieces are concave, with values strictly above $3/14$ at their endpoints. The last is constant and larger.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.62cm,y=.85cm,every node/.style={font=\small}]
\fill[sea!10] (0,0)--(2,1)--(5,2)--(7,3)--(7,0)--cycle;
\draw[ink,->](0,0)--(7.65,0)node[right]{$t$};
\draw[ink,->](0,0)--(0,4.35)node[above]{$A(t,1)$};
\draw[gray,densely dashed](0,0)--(7,3.5)node[above]{$t/2$};
\foreach \x/\y in {2/1,5/2,7/3}{
 \draw[ink!50,dotted](\x,0)--(\x,\y);
 \node[below]at(\x,0){$\x$};}
\draw[rust,thick,dashed] (5,2)--(7,2.6667);
\draw[sea,very thick](0,0)--(2,1)--(5,2)--(7,3);
\node[sea,above] at (3.5,1.96){$(t+1)/3$};
\node[sea,above] at (5.7,3.08){$(t-1)/2$};
\node[below,rust]at(6.12,1.87){$A_1$ continued};
\node[below left]at(0,0){$0$};
\end{tikzpicture}
\caption{The minimizing ratio in Lemma~\ref{lem:area}, scaled to $p=1$ and $d=7$. The last two units of the interval use the independent set outside a longest cycle.}
\label{fig:area}
\end{figure}

\begin{thm}\label{thm:upper}
For every graph of order $n$, every integer $\psi(G)\le p\le\chi(G)$ and $d=\chi(G)-p$,
\begin{equation}\label{eq:strong}
                 n\ge p+\frac d6+\frac3{14}d^2 .
\end{equation}
For $d>0$ one may use $J(p/d)$ instead of $3/14$.
\end{thm}

\begin{proof}
For $d=0$ the assertion follows from $n\ge\chi(G)$. For $d>0$ apply \eqref{eq:sumA} and Lemma~\ref{lem:area}.
\end{proof}

In particular the stronger numerical estimate applies to any span parameter between $\psi$ and $\chi$. The one-parameter estimate $d(d+1)\le6n$ of Chen \cite{chen} used the uniform lower bound $a\ge t/3$ at each step. The improvement here results from two uses of the available information. We keep $p$ fixed during deletion and reconsider the case of a longest cycle that misses vertices.

\subsection{Consequences for nearly extremal orders}

Here and below we distinguish a constant in an upper estimate from a sharp leading constant. The proof does give restrictions on any sequence that might reach the numerical upper estimate.

\begin{cor}\label{cor:ratio}
Suppose $G_j$ have orders $n_j$, $\psi(G_j)\le p_j\le\chi(G_j)$ with integral $p_j$, and $d_j=\chi(G_j)-p_j\to\infty$. If $n_j/d_j^2\to3/14$, then
\[
             \frac{p_j}{d_j}\to\frac17,\qquad
             \frac{\chi(G_j)}{d_j}\to\frac87 .
\]
In this case the $d_j$ independent sets removed as in \eqref{eq:sumA} leave $o(n_j)$ vertices.
\end{cor}
\begin{proof}
The bound on $J$ forces $J(p_j/d_j)\to3/14$. The function stays uniformly above its minimum outside any neighbourhood of $1/7$, including on its constant tail. This gives the ratios. The first inequality of \eqref{eq:sumA} bounds the remaining order by $n_j-3d_j^2/14$.
\end{proof}

The number of steps in which the independence estimate could have substantial slack is also restricted. For each fixed $\eta>0$, in the setting of Corollary~\ref{cor:ratio}, only $o(d_j)$ of the removed sets can have size at least
\[
                      A(d_j-i,p_j)+\eta d_j
\]
at step $i$. More precisely their number divided by $d_j$ tends to zero, since their total excess is at most $n_j-3d_j^2/14$.

\subsection{A bound without the sharp connectivity input}

The numerical refinement is separate from the order of growth. For completeness, if one uses only the theorem of Nguyen \cite{nguyen}, take a graph with independence number $a\ge1$. When $Q=\chi(G)\ge4a+1$ the same choice $k=a$, $m=Q-2a+2$ in Lemma~\ref{lem:chen} gives $\psi(G)\ge Q-2a+1$. Otherwise $Q\le4a$. Thus $\chi(G)-\psi(G)\le4a$ in all cases. Summing the resulting estimate $(d-i)/4$ over $i=0,\ldots,d-1$ gives $d(d+1)\le8n$. In particular the exponent in Theorem~\ref{main:gap} and the order lower bounds in Theorem~\ref{main:packing} also follow using this earlier connectivity result.

\section{Disjoint cycles from a search forest}\label{sec:dfs}

A union of paths can easily cover a graph with small independence number. Odd cycles present a different problem. There can be vertices on no odd cycle, so complete coverage is too much to ask. We cover a set whose deletion leaves few colours. The proof works for a whole family of congruence conditions.

\subsection{Rooted forests and comparable edges}

A rooted forest on $V(G)$ is a \emph{search forest} for $G$ if each forest edge belongs to $G$ and the ends of every edge of $G$ are comparable in the ancestor order. We use depth zero at the roots. A leaf has no children, so an isolated root is a leaf. A branch vertex has at least two children.

Every finite graph has such a forest. For a connected component choose a root $v$, and in each component after removing $v$ choose a neighbour of $v$ as its root. Construct the trees in those components by induction and attach their roots to $v$. Edges within a component are comparable by induction. The other edges have an end at $v$. This is the familiar depth-first property, for which see also Tarjan \cite{tarjan}.

If the forest has $c$ roots, $L$ leaves and $B$ branch vertices, then
\begin{equation}\label{eq:leaf}
              B\le L-c,\qquad L\le\alpha(G).
\end{equation}
The first inequality follows by summing the numbers of children minus one at all vertices. The sum is $-c$, leaves contribute $-1$ each and branch vertices at least one each. For the second, distinct leaves are incomparable in the forest.

\begin{lem}\label{lem:pathcover}
The vertices of any graph can be partitioned into at most $\alpha(G)$ paths.
\end{lem}
\begin{proof}
Keep exactly one child edge from each nonleaf of a search forest. The resulting disjoint paths each end at a different leaf.
\end{proof}

This is the undirected case of the Gallai--Milgram path partition theorem \cite{gm}. For arbitrary cycles a classical partition theorem of P\'osa permits singleton vertices and single edges as degenerate cycles \cite{posa}. For odd cycles, allowing arbitrary numbers of such exceptions would not suffice for our purpose. We will control the chromatic number induced by all exceptions together.

\subsection{Packing congruent lengths}

Fix $q\ge2$. An edge of $G$ is \emph{marked} if the depths of its ends in the search forest are congruent modulo $q$. The shallower end is the top, and the deeper end is the bottom. The tree path from the top to the bottom is the interval of the edge. It has length a positive multiple of $q$, so together with the marked edge it forms a simple cycle of length $1\bmod q$.

\begin{thm}\label{thm:dfs}
For a search forest with $B$ branch vertices and every integer $q\ge2$ there exist at most
\[
                              q\alpha(G)+B
\]
vertex-disjoint cycles of length $1\bmod q$ whose removal leaves a $q$-colourable graph. The cycles may be taken as intervals closed by marked edges. The remaining vertices can be coloured by their original depths modulo $q$.
\end{thm}

\begin{proof}
Use the following rule while a marked edge has both endpoints still present.
\begin{enumerate}
\item Choose a top $x$ of minimum depth among the available marked edges.
\item Among the edges with this top, choose a bottom $y$ of greatest depth.
\item Remove the entire interval $[x,y]$ and keep the resulting cycle.
\end{enumerate}
The depths and ancestor relations always refer to the initial forest. Choices between different tops at the same depth and between equally deep bottoms are arbitrary.

First we verify that each interval is present in full when needed. This holds initially. Suppose it holds at the start of a step. If the interval of a marked edge with both endpoints surviving the step met $[x,y]$, its top would be comparable with $x$, since they have a common descendant. The top cannot be at or below $x$, since in that case it would be on $[x,y]$ and so have been removed. It must then be strictly above $x$. This contradicts the minimum depth rule. Thus all subsequent marked edges with surviving ends still have their full intervals.

The cycles are disjoint, and after the last step no edge has both endpoints of the same depth residue among the remaining vertices. It remains to count cycles. At most $B$ removed intervals contain a branch vertex of the original forest. Consider an interval $[x,y]$ that contains no such vertex. Among the descendants of $x$ at depths at most the depth of $y$, all vertices are on this one interval. Every later top has depth at least that of $x$. If a later top of the same residue were adjacent to $x$, comparability would make it a descendant, necessarily deeper than $y$. It was present at the choice of $y$ and would have been a deeper available bottom, a contradiction.

Consequently the tops of the intervals containing no branch vertex form $q$ independent sets, by their depth residues. There are at most $q\alpha(G)$ such intervals, proving the theorem.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[every node/.style={font=\small},thick]
\begin{scope}[xshift=-.4cm]
\foreach \x in {0,2,...,8}{
 \fill[ink!6] (-.22,-.37*\x-.18) rectangle (1.52,-.37*\x+.18);}
\draw[ink] (0,.37)--(0,-2.96);
\foreach \x in {-1,...,8}{\fill[ink](0,-.37*\x)circle(1.9pt);}
\draw[sea,very thick](0,0)--(0,-1.48);
\draw[sea,very thick](0,0) to[bend right=70] (0,-1.48);
\draw[rust,dashed](0,0) to[bend left=64] (0,-2.96);
\node[left]at(-.09,0){$x$};
\node[left]at(-.09,-1.48){$y$};
\node[left]at(-.09,-2.96){$z$};
\node[below,align=center]at(.45,-3.4){$xz$ would have\\a deeper bottom};
\end{scope}
\begin{scope}[xshift=4.9cm]
\draw[ink](0,.37)--(0,-.74)--(-1,-1.11)--(-1,-2.22);
\draw[ink](0,-.74)--(1,-1.11)--(1,-2.22);
\foreach \x in {-1,...,2}{\fill[ink](0,-.37*\x)circle(1.9pt);}
\foreach \x in {3,...,6}{
 \fill[ink](-1,-.37*\x)circle(1.9pt)(1,-.37*\x)circle(1.9pt);}
\draw[sea,very thick](0,0)--(0,-.74)--(-1,-1.11)--(-1,-2.22);
\draw[sea,very thick](0,0) to[bend right=72] (-1,-2.22);
\draw[rust,dashed](0,0)to[bend left=70] (1,-1.48);
\fill[rust](0,-.74)circle(3pt);
\node[above right]at(0,0){$x$};
\node[right]at(1,-1.48){$z$};
\node[left]at(-1,-2.22){$y$};
\node[below,align=center]at(0,-3.4){an interval charged\\to a branch vertex};
\end{scope}
\begin{scope}[xshift=10.1cm]
\draw[ink] (0,.37)--(0,-2.96);
\foreach \x in {-1,...,8}{\fill[ink](0,-.37*\x)circle(1.9pt);}
\draw[sea,very thick](0,-.74)--(0,-2.22);
\draw[sea,very thick](0,-.74)to[bend left=70](0,-2.22);
\draw[rust,dashed](0,0)to[bend right=60](0,-2.96);
\node[right]at(0,-.74){$x$};
\node[right]at(0,-2.22){$y$};
\node[right]at(0,0){$w$};
\node[right]at(0,-2.96){$z$};
\node[below,align=center]at(0,-3.4){$wz$ would have\\a shallower top};
\end{scope}
\end{tikzpicture}
\caption{The choice of a marked edge $xy$ when $q=2$. In the first and third drawings the dashed edge precludes that choice. In the middle drawing the edge $xz$ can exist, and the branch vertex pays for the interval.}
\end{figure}

\subsection{What the remainder bound means}

Write $\psi_{q,h}$ for the maximum chromatic number induced by the vertices of at most $h$ disjoint cycles of length $1\bmod q$. In particular $\psi_{2,h}=\psi_h$. Let $c(G)$ count nonempty connected components. By \eqref{eq:leaf} and Theorem~\ref{thm:dfs},
\begin{equation}\label{eq:dfscost}
 \chi(G)\le\psi_{q,h}(G)+q
 \quad\text{whenever}\quad
 h\ge(q+1)\alpha(G)-c(G).
\end{equation}
Here and below a packing may be empty. In a complete graph on $q$ vertices no cycle has the requisite length, so the additive term $q$ cannot be decreased uniformly, regardless of the number of cycles allowed.

There is also no bound on the number of cycles in Theorem~\ref{thm:dfs} that is sublinear in the independence number for fixed $q$. Take a disjoint union of $a$ cliques of order $q+1$. Its independence number is $a$. A packing leaving a $q$-colourable graph has to use a cycle in every component. The same obstruction persists in a connected graph on adding one vertex adjacent to all the cliques. Indeed a simple cycle can use vertices of only one clique apart from this new vertex. The independence number remains $a$.

For $q=2$, disjointness alone is imposed. Edges can join the chosen cycles, and a cycle can have chords. This matters in applying \eqref{eq:dfscost}. The induced odd cycle packing number studied, for example, by Dvo\v{r}\'ak and Pek\'arek \cite{oddpacking} imposes further restrictions on the induced graph of the packing. Those restrictions would change the covering problem substantially.

\section{Order bounds from packing}\label{sec:residue}

\subsection{A general deletion principle}

Call an integer parameter $\lambda$ monotone here if $\lambda(H)\le\lambda(G)$ for every induced subgraph $H$ of $G$. The span parameters in this paper are monotone. An admissible family of witnesses in $H$ is also a family in $G$ inducing precisely the same graph on its vertices.

\begin{lem}\label{lem:strip}
Suppose $\lambda$ is monotone, $0\le\lambda(G)\le\chi(G)$ and for a fixed nonnegative integer $s$ and a function $f$ on the positive integers,
\[
        \alpha(H)\ge f(t)\quad\text{if }\chi(H)-\lambda(H)\ge s+t.
\]
Assume also there is a nondecreasing function $f_0$ on the positive integers with $\alpha(H)\ge f_0(t)$ whenever $\chi(H)-\lambda(H)\ge t$. Then for $p=\lambda(G)$ and $d=\chi(G)-p$,
\[
 n\ge p+\sum_{j=1}^d
       \begin{cases}
         f_0(j)&j\le s,\\
         \max\{f_0(j),f(j-s)\}&j>s .
       \end{cases}
\]
\end{lem}
\begin{proof}
After $i<d$ deletions of independent sets the loss is still at least $d-i$. Bound the size of the next maximum independent set using each applicable hypothesis. The final graph has at least $p$ vertices.
\end{proof}

For path and odd-cycle families we can use $A(j,p)$ instead of $f_0(j)$ in the same proof. This bound involves the initial $p$ and is valid since it remains an upper bound for the odd-cycle span.

\begin{prop}\label{prop:packupper}
For $h\ge1$ the following are necessary order bounds.
\begin{enumerate}
\item If $p=\pi_h(G)$ and $d=\chi(G)-p$, then
\[
              n\ge p+\sum_{j=1}^d\max\{A(j,p),h+1\}.
\]
\item If $p=\psi_h(G)$ and $d=\chi(G)-p$, then
\[
 n\ge p+\sum_{j=1}^d
     \max\left\{ A(j,p),\,
        \mathbf 1_{\{j>2\}}\ceil{\frac{h+2}{3}}\right\}.
\]
In particular $n\ge p+(d-2)_+(h+2)/3$.
\end{enumerate}
\end{prop}

\begin{proof}
A graph with positive path loss has $\alpha\ge h+1$ by Lemma~\ref{lem:pathcover}. An odd-cycle loss of at least three forces $3\alpha-1>h$ by \eqref{eq:dfscost}, since the graph is nonempty. The deletion argument gives the displays.
\end{proof}

Combining Theorem~\ref{thm:upper} and Proposition~\ref{prop:packupper}, the order needed for a path loss of at least $d$ is at least
\begin{equation}\label{eq:lowerorder}
          \max\{3d^2/14,d(h+1)\}.
\end{equation}
For an odd-cycle loss of at least $d\ge3$, replace $d(h+1)$ by $(d-2)(h+2)/3$, which is at least $dh/9$. Since the maximum of two positive numbers is at least half their sum, these give the lower bounds in Theorem~\ref{main:packing}. The complete graphs $K_1,K_2$ prove the claims at $d=1,2$ for odd cycles, since no graph has chromatic number larger than its order.

\subsection{One cycle of prescribed length residue}

The next estimate also applies to residues other than one. Given $q\ge2$ and $r\in\ZZ/q\ZZ$, denote by $\zeta_r(G)$ the maximum chromatic number of a span of one cycle of length congruent to $r$ modulo $q$. In this notation $q$ is understood. Passing to a highly connected subgraph lets us prescribe the order of a Hamiltonian subgraph modulo $q$.

\begin{prop}\label{prop:congruence}
For all graphs,
\begin{equation}\label{eq:cong}
        \chi(G)-\zeta_r(G)\le3\alpha(G)+3q.
\end{equation}
Hence if $\lambda$ is monotone and $\zeta_r\le\lambda\le\chi$,
\[
        \chi(G)-\lambda(G)\le3q+\sqrt{6n}.
\]
\end{prop}
\begin{proof}
Let $a=\alpha(G)$, $Q=\chi(G)$ and $k=a+q$. If $Q\le3k$ the first assertion holds. Otherwise Theorem~\ref{thm:conn} gives a $(k+1)$-connected induced subgraph $H$ of chromatic number at least $Q-2k+2$. Delete between zero and $q-1$ vertices of $H$ to obtain order congruent to $r$ modulo $q$. The remaining graph has connectivity at least $a+2$ and independence number at most $a$. By Lemma~\ref{lem:succ} it is Hamiltonian. The chromatic loss from $G$ to this graph is at most $2k-2+q-1$, proving \eqref{eq:cong}.

If $d=\chi(G)-\lambda(G)>3q$, then in $d-3q$ successive maximum independent set deletions we remove at least
\[
                  \sum_{j=1}^{d-3q} j/3\ge (d-3q)^2/6
\]
vertices. This gives the second assertion.
\end{proof}

\begin{cor}\label{cor:qnecessary}
For $p=\psi_{q,h}(G)$ and $d=\chi(G)-p$, one has
\[
    n\ge\max\left\{\frac{(d-3q)_+^2}{6},
          \ p+(d-q)_+\ceil{\frac{h+2}{q+1}}\right\}.
\]
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:congruence} to $r=1$, and use \eqref{eq:dfscost} at each deletion for which the loss exceeds $q$.
\end{proof}

The condition on the length residue uses two different arguments. Prescribing the order after a small deletion works for every residue in the single-cycle estimate. The search forest argument uses specifically the residue one, since the end depths of an edge closing the cycle must belong to the same colour class. The lower construction will treat all residues at once.

\section{Repairing a word by local tests}\label{sec:test}

We turn to constructions. A colouring will select one of two colours at each of $p$ positions. There will be $M$ special binary words of length $p$. Each special word prevents a colouring of the whole graph with the palette, but gives a colouring after one designated clique is removed. Two requirements on the words pull in different directions.
\begin{itemize}
\item They must be separated so that a colouring designed for one word can deal with every clique except its own.
\item An arbitrary colouring with few extra colours must be close to a special word. If it could choose its bits independently, distance from a code could be large even when that code has many words.
\end{itemize}
We arrange the second property by imposing tests on the choices. These tests will themselves become vertices of the graph. To control extra colours it is important to bound the number of tests involving any one position.

\subsection{Counting violations}

For $p\ge1$ set $[p]=\{1,\ldots,p\}$, and let $\Ham$ denote Hamming distance on $\{0,1\}^p$. A test consists of a nonempty support $S\subseteq[p]$ and a set of forbidden assignments in $\{0,1\}^S$. It fails on $y$ when $y|_S$ is forbidden. A system $\cT$ is a finite list of tests. Repeated occurrences are counted separately. Write $u(y)$ for the number of failures and $\C$ for the set of words passing every test.

\begin{defn}
A system has width $w$, incidence bound $D$ and repair bound $R$ if each support has size at most $w$, every position occurs in at most $D$ tests and
\begin{equation}\label{eq:repair}
                       \min_{x\in\C}\Ham(x,y)\le R\,u(y)
\end{equation}
for every word $y$. We require $\C\ne\varnothing$.
\end{defn}

The width and incidence bounds are upper bounds. In particular the total number of tests is at most $Dp$. When this number is proportional to $p$, \eqref{eq:repair} is the usual linear rejection estimate for a locally testable code. A strong general existence theory is available for codes with positive rate as well as positive relative distance \cite{delt}. Here the desired number of words will often be linear in $p$, which is far below exponential. We require control of the number of words as well as their distance. The following elementary ingredients give that flexibility.

\subsection{Equality tests with small incidence}

\begin{lem}\label{lem:exp}
For each $m\ge1$ there exists a list of pairwise equality tests on $[m]$ such that each position is in at most $20$ tests and majority correction changes at most half as many bits as there are failed tests.
\end{lem}

\begin{proof}
Use ten independent uniform permutations of $[m]$. For each permutation $\sigma$ include the equality of the bits at $i$ and $\sigma(i)$ for every $i$ with $\sigma(i)\ne i$. Keep the orientation for counting. Each position occurs at most once as a source and once as a target per permutation.

Fix $U\subseteq[m]$, $1\le u=|U|\le m/2$. Among the $10u$ images with sources in $U$, if fewer than $u$ leave $U$ then some set of $9u$ specified images all lie in $U$. For one permutation, the probability that $l$ prescribed distinct sources have their images in $U$ is at most $(u/m)^l$. For $l\le u$ this follows by multiplying the factors $(u-j)/(m-j)$, and for $l>u$ the event is empty. Independence gives the bound $(u/m)^{9u}$ for any fixed set of $9u$ images across the ten permutations.

Taking a union over the sets of positions and all $U$ of size $u$ gives a bound of
\[
 \binom{m}{u}\binom{10u}{u}(u/m)^{9u}
     \le\left[10e^2 (u/m)^8\right]^u .
\]
Here $\binom ab\le (ea/b)^b$ follows from the binomial theorem applied at $b/a$ and $(1+b/a)^a\le e^b$. Since $10e^2/2^8<1/2$, the sum of the displayed bounds over $u\ge1$ is strictly less than one. Some choice of permutations has at least $u$ exits for every such $U$. Removing loops has no effect on this count.

Take $U$ to be the minority positions of the assignment, using either side in a tie. If $U$ is empty nothing changes. Otherwise there are at least $|U|$ exits. For each permutation the number of entries into $U$ equals the number of exits. Every one of these directed occurrences gives a failed test. The total is at least $2|U|$, as claimed.
\end{proof}

Expansion is being used only for equality constraints. It converts the number of failed comparisons into a count of bits that have to be changed. Related uses of bounded degree expansion in coding appear in the work of Sipser and Spielman \cite{ss}. For the general graph-theoretic background see Hoory, Linial and Wigderson \cite{hlw}.

\subsection{The linearity check}

Our second ingredient is the binary linearity test of Blum, Luby and Rubinfeld \cite{blr}. We give the Fourier calculation in the form needed for counting changes. For the analysis of this test in characteristic two see Bellare, Coppersmith, H\aa stad, Kiwi and Sudan \cite{bchks}.

\begin{lem}\label{lem:blr}
Let $E=\F_2^r$, $s=|E|$ and $f:E\to\F_2$. If
\[
             f(x)+f(y)+f(x+y)=0
\]
fails on a fraction $\delta$ of the ordered pairs in $E^2$, there is a linear map $l:E\to\F_2$ disagreeing with $f$ at at most $\delta s$ points.
\end{lem}

\begin{proof}
Use the real function $g(x)=(-1)^{f(x)}$ and the characters
$\gamma_z(x)=(-1)^{z\cdot x}$, $z\in E$. In the inner product given by the average over $E$, these $s$ characters form an orthonormal basis. For distinct indices pairing the summation points by addition of a vector on which the two characters differ proves orthogonality. Thus with $\widehat g(z)=\E_x g(x)\gamma_z(x)$,
\[
            g=\sum_z\widehat g(z)\gamma_z,\qquad
            \sum_z\widehat g(z)^2=1 .
\]
Expanding in these characters and using $\gamma_z(x+y)=\gamma_z(x)\gamma_z(y)$,
\[
  1-2\delta=\E_{x,y}g(x)g(y)g(x+y)
            =\sum_z\widehat g(z)^3\le\max_z\widehat g(z).
\]
The inequality follows by bounding one factor of each cube by the maximum and summing the squares. For a maximizing $z$ the disagreement fraction with $x\mapsto z\cdot x$ is $(1-\widehat g(z))/2\le\delta$.
\end{proof}

Each invocation of this test over the full square of inputs uses $s^2$ equations for $s$ values. Using just one bit for each value would therefore give high incidence. We give every occurrence of an input its own position, with a controlled reuse of each position in the three slots of the equation.

\section{Blocks of a common length}\label{sec:blocks}

We describe blocks that encode different numbers of free bits, all having the same length and the same minimum distance. The block length is a square power of two. The smaller blocks of information use repetitions of their arrays, and their consistency is enforced across repetitions.

\subsection{Distributing the three slots}

Fix $r\ge2$, put $s=2^r$ and let $P_0=s^2$. For any $1\le e\le r$ take
\[
             E=\F_2^e,\qquad t=2^e,\qquad a=P_0/t^2 .
\]
The positions of a block are triples $(x,y,j)\in E^2\times[a]$. There are $P_0$ of them. The words of the block are exactly
\begin{equation}\label{eq:block}
                   w(x,y,j)=l(x),\qquad l:E\to\F_2\ \text{linear}.
\end{equation}
There are $t$ such words. A nonzero linear map is one on half of $E$, so the Hamming distance between any two distinct words is $P_0/2$.

For each fixed $x$ take the row of $ta$ positions with that first coordinate and use Lemma~\ref{lem:exp} on the row. Add the following equations for every $x,y,j$:
\begin{equation}\label{eq:parity}
    w(x,y,j)+w(y,x,j)+w(x+y,x,j)=0\qquad\text{in }\F_2 .
\end{equation}
Cancel equal terms in pairs. The support after cancellation has size one or three, and there are at most four forbidden assignments per equation. Each of
\[
             (x,y)\mapsto(x,y),\quad (x,y)\mapsto(y,x),\quad
             (x,y)\mapsto(x+y,x)
\]
is a bijection of $E^2$. The third inverse sends $(u,v)$ to $(v,u+v)$. Thus each position belongs to at most three of the new equations, including all repetitions. In the row tests only the first coordinate remains fixed. In the parity tests only the repetition index remains fixed.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=.88,every node/.style={font=\small}]
\foreach \j in {2,1,0}{
 \begin{scope}[xshift=\j*3.95cm,yshift=\j*.27cm]
 \fill[sea!15](0,2.16) rectangle (2.88,1.44);
 \draw[step=.72cm,ink!45] (0,0) grid (2.88,2.88);
 \draw[ink](0,0) rectangle (2.88,2.88);
 \foreach \x/\y in {2/1,1/2,1/3}{
  \fill[rust](.36+.72*\x,2.52-.72*\y) circle(3pt);}
 \node[below] at (1.44,-.15){copy \the\numexpr\j+1\relax};
 \end{scope}}
\draw[sea,dashed,thick](0,1.8)--(2.88,1.8)--(3.95,2.07)--(6.83,2.07)--(7.9,2.34)--(10.78,2.34);
\foreach \i in {0,...,3}{
 \node[left]at(-.06,2.52-.72*\i){\ifcase\i $00$\or$01$\or$10$\or$11$\fi};
 \node[above]at(.36+.72*\i,2.92){\ifcase\i $00$\or$01$\or$10$\or$11$\fi};}
\end{tikzpicture}
\caption{Three copies from a block with $e=2$. The shaded row belongs to a single equality group through all copies. The three marked cells in each copy give the parity check with $x=01$ and $y=10$.}
\end{figure}

\begin{lem}\label{lem:repair}
The row and parity tests define exactly the words in \eqref{eq:block}, with width three, incidence bound $23$ and repair bound $2$.
\end{lem}

\begin{proof}
The displayed words pass the tests. Conversely zero row failures imply a common value $f(x)$ on each row by Lemma~\ref{lem:exp}. The parity equations then say that $f$ is additive, which for $\F_2$ implies linearity.

Consider an arbitrary assignment. Suppose $u_0$ row tests and $u_1$ parity tests fail. Correct each row by majority. At most $u_0/2$ bits change. Since at most three parity equations see any given bit, at most $u_1+3u_0/2$ parity equations now fail. Write $f(x)$ for the new row values. Each failed equation of $f$ on $E^2$ accounts for $a$ failed tests. Thus the failure fraction on $E^2$ is at most
\[
                    \frac{u_1+3u_0/2}{P_0}.
\]
Apply Lemma~\ref{lem:blr} and change the resulting disagreeing rows. Each has $ta$ entries. The cost of this step is bounded by
\[
              \frac{u_1+3u_0/2}{P_0}\,t\cdot ta
                 =u_1+3u_0/2.
\]
Adding the first cost gives at most $2u_0+u_1\le2(u_0+u_1)$.
\end{proof}

\subsection{Choosing the number of words}

A product of blocks has independent choices in its factors and no tests crossing between them. A word fails as many tests as the sum of the failures of its blocks, and the distance to the nearest valid word is the sum of the block distances. Its minimum distance from a \emph{different} valid word, when the given word is itself valid, is always $P_0/2$.

\begin{prop}\label{prop:wordcount}
For $r\ge2$ and $L\ge0$ integers, let $s=2^r$ and $P_0=s^2$. There is a binary test system with
\[
 \begin{aligned}
 p &= P_0\left(2+\ceil{L/r}\right),\\
 M&=|\C|=P_0\,2^L,\qquad
 \min_{x\ne y\in\C}\Ham(x,y)=P_0/2.
 \end{aligned}
\]
It has width three, incidence bound $23$, repair bound $2$ and at most four forbidden assignments at each test.
\end{prop}

\begin{proof}
Use first two blocks with $e=r$. If $L>0$ write $L$ as a sum of $\ceil{L/r}$ positive integers at most $r$, by taking as many $r$'s as possible and using the remainder if nonzero. Add a block for each summand, with that value of $e$. Lemma~\ref{lem:repair} and the product observations give all the assertions. The initial two blocks alone supply $s^2$ words.
\end{proof}

The size of the family can thus be doubled any number of times without sacrificing its absolute minimum distance. Changing the number of free bits from $2r$ to $3r$ costs only one additional block. This feature will be useful when a vertex can be visited repeatedly. Holding the test incidence fixed while making all these choices is equally important. It will let us give one conversion rate between the number of excess colours and the Hamming distance, without any dependence on the number of blocks.

\section{A graph for a system of tests}\label{sec:graph}

We give the conversion for any binary test system. The number of words, the common length, the minimum distance and the cost of repair will have different roles. The construction uses the palette and attached cliques of Chen \cite[Section~4]{chen}. The extra vertices enforce the local tests. Their adjacency rule lets us count violations by counting disjoint supports.

\subsection{The core}

Let $p\ge2$ and use a binary system $\cT$ of width $w$, incidence bound $D$ and repair bound $R$. Write $f$ for an upper bound on the number of forbidden assignments at a single test. The set $\C$ of words has size $M\ge2$ and minimum distance $\delta$. Begin with two disjoint cliques
\[
        P=\{a_i^0,a_i^1:i\in[p]\},\qquad Z=\{z_i:i\in[p]\}.
\]
For each $i$, join $z_i$ to all of $P$ except $a_i^0,a_i^1$. We call the colours used on $P$ the \emph{palette}. The vertices of $Z$ record choices of bits.

For each occurrence of a test with support $S$ and each assignment $\beta$ forbidden by it, add a vertex $u_{S,\beta}$, retaining the occurrence as part of the label even when it is suppressed in the notation. Call the set of all such vertices $U$. Its adjacencies are as follows.
\begin{enumerate}
\item The neighbours of $u_{S,\beta}$ in $Z$ are the $z_i$ with $i\in S$.
\item Its neighbours in $P$ are all palette vertices except
\[
                         \{a_i^{\beta_i}:i\in S\}.
\]
\item Two vertices in $U$ are adjacent exactly when their supports are disjoint.
\end{enumerate}
The induced graph on $P\cup Z\cup U$ is the core. Its order is at most
\begin{equation}\label{eq:coresize}
                      (3+fD)p,
\end{equation}
since the number of tests is at most $Dp$. In particular with the test systems in Proposition~\ref{prop:wordcount} it is at most $95p$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},thick]
\foreach \i in {1,...,4}{
 \pgfmathsetmacro{\x}{2.78*(\i-1)}
 \filldraw[fill=ink!5,draw=ink!25,rounded corners=4pt] (\x-.55,-.52) rectangle (\x+1.55,.52);
 \foreach \j in {0,1}{
   \node[circle,draw=ink,fill=white,inner sep=3pt] (p\i\j) at (\x+\j,0) {$a_{\i}^{\j}$};}
 \node[circle,draw=ink,fill=ink!6,inner sep=4pt] (z\i) at (\x+.5,-2.5) {$z_{\i}$};}
\node[rounded corners,draw=sea,fill=sea!6,inner sep=5pt] (u) at (4.67,1.85) {$u_{\{1,2,4\},(0,1,0)}$};
\foreach \i/\j in {1/0,2/1,4/0}{
 \draw[sea,densely dashed](u.south)--(p\i\j.north);
 \draw[rust,densely dashed](p\i\j.south)--(z\i.north);}
\draw[ink!60] (u.west) --(-1.05,1.85)--(-1.05,-1.85)--(z1.west);
\draw[ink!60] (u.east)--(10.4,1.85)--(10.4,-1.85)--(z4.east);
\draw[ink!60] ([xshift=-2mm]u.south)--(4.72,.85)--(4.72,-1.55)--(z2.north east);
\node[left,ink] at (-1.14,0){$P$};
\node[left,ink] at (-1.14,-2.5){$Z$};
\end{tikzpicture}
\caption{One forbidden assignment. The upper dashed segments show the only palette colours allowed at the test vertex. The lower dashed segments show those same colours chosen on $Z$. The three solid edges then exclude every allowed colour. Clique edges and the other adjacencies are suppressed.}
\label{fig:test}
\end{figure}

\begin{lem}\label{lem:core}
Every valid word $y\in\C$ gives a proper colouring of the core with $2p$ colours in which $z_i$ has the colour of $a_i^{y_i}$. Conversely every proper colouring of the core with $2p$ colours gives a valid word by this rule.
\end{lem}
\begin{proof}
Use a distinct colour at each vertex of $P$. Assign colours to $Z$ as prescribed. Distinct vertices of $Z$ use colours from disjoint pairs. At $u_{S,\beta}$ choose any $i\in S$ with $y_i\ne\beta_i$, and give the vertex the colour of $a_i^{\beta_i}$. That colour is available at this vertex and is absent from its neighbours in $Z$. Two adjacent vertices of $U$ choose indices in disjoint supports, so their colours differ. We call any such colouring canonical for $y$.

Conversely with only the palette available each $z_i$ must choose from its indicated pair. If the resulting word failed a test, the vertex for the forbidden assignment actually chosen would have no available colour.
\end{proof}

\subsection{What an extra colour can change}

Define
\begin{equation}\label{eq:K}
                           K=R D(1+w).
\end{equation}
The following form of stability allows arbitrary reuse of the extra colours between $Z$ and $U$.

\begin{lem}\label{lem:stability}
In any proper colouring of the core with a palette and at most $t$ further colours, fill a word $y$ as follows. Wherever $z_i$ uses a palette colour, take the corresponding bit. At every other position use either bit. Then
\[
                  \min_{x\in\C}\Ham(x,y)\le Kt.
\]
\end{lem}
\begin{proof}
Let $I$ be the set where the bit can be filled arbitrarily. Since $Z$ is a clique, $|I|\le t$. At most $Dt$ tests meet $I$.

For each failed test avoiding $I$, take its vertex in $U$ for the actual forbidden assignment. All its permitted palette colours are blocked by neighbours in $Z$. Thus the vertex uses an extra colour. Choose a maximal sublist of these failed occurrences with pairwise disjoint supports. The corresponding vertices form a clique, hence the sublist has size at most $t$. Its supports cover at most $wt$ positions. By maximality every failed test avoiding $I$ meets this union. At most $Dwt$ tests can meet it.

We have bounded $u(y)$ by $D(1+w)t$. Apply \eqref{eq:repair}.
\end{proof}

Counting a maximal disjoint sublist permits repeated tests without charging a factor for the number of forbidden assignments. The latter number enters only in \eqref{eq:coresize}. In particular the specific constants given by the block construction are
\[
                 K=2\cdot23\cdot4=184,\qquad K+1=185 .
\]

\subsection{A clique for every valid word}

Choose integers $\ell_x\ge0$ for $x\in\C$. For each $x$ add a separate clique $Q_x$ on $\ell_x$ vertices, possibly empty. Its vertices have identical neighbours outside $Q_x$, namely
\begin{equation}\label{eq:R}
                    R_x=Z\cup\{a_i^{1-x_i}:i\in[p]\}.
\end{equation}
There are no edges between different attached cliques and none between them and the test vertices. We write $G(\cT,\ell)$ for the resulting graph, where $\ell$ can denote a list or the common size if the sizes are equal.

If the core has its canonical colouring for $y$, then the number of palette colours absent from $R_x$ is exactly $\Ham(x,y)$. Indeed, index $i$ contributes two different colours to $R_x$ if $x_i=y_i$, and one colour if $x_i\ne y_i$. Different indices use distinct colour pairs. Thus the missing colours are exactly the colours of $a_i^{x_i}$ for which $x_i\ne y_i$.

For an arbitrary core colouring $\varphi$ from a set of $2p+t$ colours, containing $t$ beyond the palette, use the word $y$ and set $I$ from Lemma~\ref{lem:stability}. We have the exact count
\begin{equation}\label{eq:cost}
  |\varphi(R_x)|=2p-\card{\{i\notin I:x_i\ne y_i\}} .
\end{equation}
At an exceptional position the outside colour at $z_i$ is distinct from all palette colours and from the other outside colours in $Z$. That position contributes two colours, independently of how $y_i$ was filled. This explains why a colouring with many erased bits does not obtain an additional supply of palette colours at every clique.

\begin{prop}\label{prop:global}
For equal attached sizes $\ell\ge1$ the graph satisfies
\[
            2p+\ceil{\frac{\ell}{K+1}}\le\chi(G)\le2p+\ell.
\]
For arbitrary sizes, if $0\le\ell_x\le\delta$ for all $x$, the graph $G-Q_y$ is $2p$-colourable for each $y\in\C$.
\end{prop}
\begin{proof}
For the upper bound extend a canonical colouring with $\ell$ common new colours on all the cliques. For the lower bound take a colouring with $2p+t$ colours. Lemma~\ref{lem:stability} gives some $x$ with $\Ham(x,y)\le Kt$. By \eqref{eq:cost}, the neighbourhood $R_x$ uses at least $2p-Kt$ colours. Every one of the $\ell$ colours on $Q_x$ must lie outside that set, so $2p+t\ge2p-Kt+\ell$.

For the last assertion use a canonical colouring for $y$. At every $Q_x$ with $x\ne y$ the missing palette contains at least $\delta$ colours. Assign distinct colours from them to the vertices of $Q_x$. There is no further compatibility condition between cliques.
\end{proof}

\subsection{Counting visits}

Only $P\cup Z$ has neighbours in the attached cliques. Its order $3p$ will suffice in counting visits, even if the test system has many auxiliary vertices.

\begin{lem}\label{lem:miss}
Consider a list of at most $h$ walks in $G$ using each vertex of $P\cup Z$ at most $b$ times in total. If
\begin{equation}\label{eq:many}
                         M>3bp+h
\end{equation}
and all $\ell_x\le\delta$, the span of the union of the walks is $2p$-colourable.
\end{lem}
\begin{proof}
Remove the occurrences of vertices in $P\cup Z$ from the lists of successive vertices in the walks, cutting at each removed position. This leaves at most $3bp+h$ nonempty runs. Each is contained in $U$ or one attached clique, since in the remaining graph no attached clique has a neighbour outside itself. At least one label $y$ has no vertex of $Q_y$ visited. The colouring of $G-Q_y$ in Proposition~\ref{prop:global} works on the entire union.
\end{proof}

We count a walk as a list of vertex occurrences and permit a one-vertex walk. In particular $b=1$ covers the case of disjoint paths. For cycles regarded as paths by discarding one edge, no vertex is counted twice.

\begin{lem}\label{lem:cyclepalette}
For each integer $0\le j\le p$, some cycle of length $2p+j$ has a vertex set containing $P$.
\end{lem}
\begin{proof}
Order $P$ cyclically with $a_i^0,a_i^1$ consecutive for every $i$. For $1\le i\le j$ insert $z_i$ between the two vertices of the pair of index $i+1$, reading $p+1$ as one. These are distinct pairs, and $p\ge2$ ensures that the two required edges exist at each insertion.
\end{proof}

In particular $\psi(G)\ge2p$ even though $P$ has even order. If \eqref{eq:many} holds with $b=1$ and all cliques have size at most $\delta$, Lemmas~\ref{lem:miss} and \ref{lem:cyclepalette} give
\[
              \omega(G)=\psi(G)=\pi(G)=\psi_h(G)=\pi_h(G)=2p.
\]
Here the upper bound on the clique number follows because the vertices of a clique admit a path. These equalities persist when we shorten any of the attached cliques, even to size zero.

\section{Choosing the order and the exact loss}\label{sec:calibration}

Three quantities must be chosen at once. The clique size has to pay for the conversion from failed tests to Hamming distance. The minimum distance must be larger than that clique size. The number of words must exceed the number of runs, which in turn depends on the length of the words. We give the choices also for repeated visits, to keep track of the cost of allowing them.

\subsection{The parameter calculation}

Take integers $d,h,b\ge1$. The parameter $b$ bounds visits to each of the $3p$ vertices in Lemma~\ref{lem:miss}. Set
\begin{equation}\label{eq:par}
 \ell=185d,\qquad s=2^r,\qquad P_0=s^2,
\end{equation}
where $r$ is the least integer at least two with $P_0\ge6\ell$. Then
\begin{equation}\label{eq:psize}
                   1110d\le P_0<4440d.
\end{equation}
Put
\[
    g=1+\log_s b,\qquad X=bg+h/P_0
\]
and choose $L$ so that $2^L$ is the least power of two at least $256X$. Use the blocks of Proposition~\ref{prop:wordcount}, so
\[
     M=2^LP_0,\quad p=P_0\left(2+\ceil{L/r}\right),\quad
                     \delta=P_0/2\ge3\ell .
\]
All test bounds in Section~\ref{sec:graph} now have absolute constants.

\begin{lem}\label{lem:choice}
The choices above give
\begin{align}
           &3bp+h<M<512(P_0 b g+h),\label{eq:Mbound}\\
           &p\le P_0\bigl(8+\log_s X\bigr).\label{eq:pbound}
\end{align}
\end{lem}
\begin{proof}
From $2^L<512X$ we get $L/r<9/r+\log_s X$. Together with $r\ge2$ this gives \eqref{eq:pbound}. Since $\log_s u\le u$ for $u\ge1$ and $s\ge4$,
\[
  \log_s X=\log_s b+\log_s(g+h/(bP_0))
               \le 2g-1+h/(bP_0).
\]
It follows that
\[
             p\le9P_0g+h/b,\qquad
             3bp+h\le27P_0bg+4h<256P_0X .
\]
The defining inequalities for $L$ now give \eqref{eq:Mbound}.
\end{proof}

\subsection{Trimming the attached cliques}

With all attached cliques of size $\ell$, Proposition~\ref{prop:global} gives $\chi(G)\ge2p+d$. A passage to smaller cliques makes the value exact. We will keep an extra minimality property for later use.

\begin{lem}\label{lem:trim}
There are sizes $\ell_x\in[1,\ell]$ such that the resulting graph $G$ satisfies
\[
            \chi(G)=2p+d,\qquad
            \chi(G-v)=2p+d-1\quad(v\in\textstyle\bigcup_x Q_x).
\]
For every $x$ one has $\ell_x\ge d$.
\end{lem}

\begin{proof}
Among the graphs obtained by retaining the core and any subsets of the attached cliques with chromatic number at least $2p+d$, take one of minimum order. It contains at least one attached vertex, since the core admits a canonical colouring. Deleting any retained attached vertex reduces the chromatic number below $2p+d$, and deletion of one vertex costs at most one colour. This gives the stated equalities.

For each $x$, the graph $G-Q_x$ has a canonical $2p$-colouring. Thus $\chi(G)\le2p+\ell_x$, giving the last claim.
\end{proof}

Although every attached vertex is critical in this graph, our claims do not require that every vertex of the core is critical. One can also pass to a chromatic-critical induced subgraph without controlling which core vertices survive. We discuss what is preserved by that operation in Section~\ref{sec:edges}.

\begin{thm}\label{thm:cal}
There is an absolute constant $C_0$ with the following property. For all integers $d,h,b\ge1$ there is a connected graph $G$ of order at most
\begin{equation}\label{eq:cal}
           C_0\left[b d^2\left(1+\frac{\log b}{\log(d+1)}\right)
                          +dh\right].
\end{equation}
It has $\chi(G)=2p+d$ and $\omega(G)=\psi(G)=2p$ for some $p$ with
\begin{equation}\label{eq:palettelen}
        p=O\left(d\left(1+\frac{\log(b+h)}{\log(d+1)}\right)\right).
\end{equation}
Every union of at most $h$ walks using each vertex at most $b$ times in total induces a $2p$-colourable graph. The graph has the structure of Lemma~\ref{lem:trim} and its valid words have minimum distance at least $3\ell$.
\end{thm}

\begin{proof}
Take the graph of Lemma~\ref{lem:trim}. The core is connected since $P$ is a clique and every other core vertex has a neighbour in $P$. Each attached vertex is adjacent to every vertex in $Z$. The span and clique claims are Lemmas~\ref{lem:miss} and \ref{lem:cyclepalette} with \eqref{eq:Mbound}. The total order is at most
\[
             95p+\ell M
               \le 95(9P_0g+h/b)+512\ell(P_0bg+h).
\]
This is $O(bd^2g+dh)$ by \eqref{eq:psize}. As $\log s\ge\tfrac12\log(d+1)$, we obtain \eqref{eq:cal}. For \eqref{eq:palettelen}, use $1+\log_s b\le 1+b\le2b$, hence $X\le 2b^2+h\le 2(b+h)^2$, in \eqref{eq:pbound}.
\end{proof}

\subsection{The path and odd-cycle profiles}

\begin{proof}[Proof of Theorems~\ref{main:packing} and~\ref{main:gap}]
Take $b=1$ in Theorem~\ref{thm:cal}. The order is at most $C_0(d^2+dh)$, and every union of at most $h$ disjoint paths has span of chromatic number at most $2p$. The odd cycle in Lemma~\ref{lem:cyclepalette} with $j=1$ gives the reverse inequality even for one odd cycle. This proves \eqref{eq:coincide} and the required order upper bounds. The lower bounds on order were proved in Section~\ref{sec:residue}.

In particular take $h=1$ and $d=\floor{\sqrt{N/(2C_0)}}$, increasing $C_0$ to at least one if needed. For $N\ge8C_0$ this is at least half the number inside the floor and the graph has order at most $N$. The upper estimate for $F_\psi$ is Theorem~\ref{thm:upper}.
\end{proof}

\begin{cor}\label{cor:profile}
There are absolute constants $c_0,c_1,C_1>0$ such that whenever $N$ is sufficiently large and $1\le h\le c_0 N$,
\[
 c_1\min\{\sqrt N,N/h\}\le F_{\pi_h}(N)
   \le F_{\psi_h}(N)\le C_1\min\{\sqrt N,N/h\}.
\]
For $h\ge N$, $F_{\pi_h}(N)=0$ and $F_{\psi_h}(N)=2$ if $N\ge2$.
\end{cor}

\begin{proof}
Let $u=\min\{\sqrt N,N/h\}$. We have $u^2\le N$ and $uh\le N$. Choose $0<\eta\le1$ with $C_0(\eta^2+\eta)\le1$. For large $N$ and $h\le(\eta/2)N$ we have $\eta u\ge2$. Use $d=\floor{\eta u}$ in Theorem~\ref{main:packing}. The upper bound follows from Theorem~\ref{thm:upper} and Proposition~\ref{prop:packupper}, since $2+3N/(h+2)\le5N/h$ for $h\le N$.

For $h\ge N$ take the singletons as paths. For odd cycles choose a maximal disjoint family. The remaining graph contains no odd cycle and is bipartite, so two further colours suffice. The graph $K_2$ gives equality.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[every node/.style={font=\small},thick]
 \fill[sea!7](0,0) rectangle (5,3.5);
 \fill[ink!5](5,0)--(5,3.5)--(10,0)--cycle;
 \draw[ink,->](0,0)--(11,0)node[right]{$\log h$};
 \draw[ink,->](0,0)--(0,4.3) node[above]{$\log u$};
 \draw[ink,densely dotted](5,0)--(5,3.5);
 \draw[very thick,sea](0,3.5)--(5,3.5)--(10,0);
 \node[above] at (2.4,3.55){$u=\sqrt N$};
 \node[above right]at(7.45,1.9){$u=N/h$};
 \node[below]at(5,0){$\tfrac12\log N$};
 \node[below]at(10,0){$\log N$};
 \node[below left]at(0,0){0};
\end{tikzpicture}
\caption{The comparison function in Corollary~\ref{cor:profile}. The estimate up to constant factors stops at a fixed small multiple of $N$, before the last integer transition.}
\end{figure}

\subsection{Longer congruence periods}

The same graph works for all congruence conditions that its palette can realize. Each length in $[2p,3p]$ occurs on a cycle containing the palette by Lemma~\ref{lem:cyclepalette}. Thus every residue modulo every $q\le p+1$ occurs, and every one of these single cycles has span of chromatic number $2p$.

\begin{cor}\label{cor:q}
For every fixed $q\ge2$,
\[
 M_{\psi_{q,h}}(d)=
 \begin{cases}
     d&1\le d\le q,\\
     \Theta_q(d^2+dh)&d\ge q+1
 \end{cases}
 \qquad(h\ge1).
\]
For a single cycle in any fixed residue class modulo $q$, the maximum loss on graphs of order at most $N$ is $\Theta_q(\sqrt N)$.
\end{cor}
\begin{proof}
For $d\le q$ take $K_d$, in which no positive cycle length is $1\bmod q$. For $d\ge q+1$, Lemma~\ref{lem:choice} and \eqref{eq:psize} ensure $p\ge q$, so the same construction gives equality of all the stated packing spans with $2p$. For the converse apply Corollary~\ref{cor:qnecessary}. The linear term is at least $dh/(q+1)^2$ since $d-q\ge d/(q+1)$. The quadratic term suffices for $d\ge6q$, while $n\ge d$ gives $n\ge d^2/(6q)$ at smaller $d$. For a single residue class use Proposition~\ref{prop:congruence} and the construction with $h=1$.
\end{proof}

\section{Multiple colours and a system of inequalities}\label{sec:multiple}

The conversion has a simple linear description at the minimum palette size. It applies also to test systems with no linearity structure. We first derive it, and then deduce exact multiple colouring numbers for the graphs just constructed.

\subsection{A grid in the unit cube}

A $b$-fold colouring with $m$ colours can be viewed as a graph homomorphism to the Kneser graph on the $b$-subsets of $[m]$, with edges between disjoint subsets. Multiple colourings in this form go back to Stahl \cite{stahl}. The fractional chromatic number is the minimum of
\[
 \sum_{I\in\I(G)}w_I,\qquad
 w_I\ge0,\qquad \sum_{I\ni v}w_I\ge1\quad(v\in V(G)),
\]
where $\I(G)$ is the family of independent sets. A $b$-fold colouring gives such weights by assigning weight $1/b$ to each colour class, adding weights for equal classes. Conversely every clique gives a lower bound by summing its constraints, since an independent set meets it at most once. Thus
\begin{equation}\label{eq:frac}
                     \omega(G)\le\cf(G)\le\frac{\chi_b(G)}b.
\end{equation}
We only need these direct inequalities. See Scheinerman and Ullman \cite{su} for the general theory.

For a vector $z\in[0,1]^p$ and a binary assignment $\beta$ on $S\subseteq[p]$, put
\[
        D_S(z,\beta)=\sum_{\substack{i\in S\\\beta_i=0}}z_i
                +\sum_{\substack{i\in S\\\beta_i=1}}(1-z_i).
\]
For binary $z$ this is the number of disagreements on $S$. Write $D(z,x)=D_{[p]}(z,x)$. For a graph $G(\cT,\ell)$ let $\mathcal P$ be the polytope in $[0,1]^p$ given by
\begin{align}
 D_S(z,\beta)&\ge1 &&\text{for every forbidden assignment},\label{eq:first}\\
 D(z,x)&\ge\ell_x &&(x\in\C).\label{eq:second}
\end{align}

\begin{thm}\label{thm:grid}
For every positive integer $b$,
\[
 \chi_b(G(\cT,\ell))=2pb
 \quad\Longleftrightarrow\quad
 \mathcal P\cap (b^{-1}\ZZ)^p\ne\varnothing.
\]
\end{thm}

\begin{proof}
The palette clique requires at least $2pb$ colours. At equality the $b$-sets $A_i^0,A_i^1$ assigned to $a_i^0,a_i^1$ partition the whole set of colours. The $b$-set assigned to $z_i$ must lie in $A_i^0\cup A_i^1$. Denote this set by $Z_i$ and put
\[
                      z_i'=\frac{|Z_i\cap A_i^1|}{b}.
\]
At the auxiliary vertex corresponding to $(S,\beta)$ only the colours
\[
                      \bigcup_{i\in S}(A_i^{\beta_i}\setminus Z_i)
\]
can be used. This set has size $bD_S(z',\beta)$, which must be at least $b$. For each clique $Q_x$ the available set is
\[
                      \bigcup_{i\in[p]}(A_i^{x_i}\setminus Z_i).
\]
It has size $bD(z',x)$ and must contain $\ell_x$ pairwise disjoint $b$-sets. This gives \eqref{eq:first} and \eqref{eq:second}.

Conversely take a point $z'$ on the grid in $\mathcal P$. Partition the colours arbitrarily into $2p$ palette sets of size $b$. For each $i$ choose $b z_i'$ colours of $A_i^1$ and $b(1-z_i')$ colours of $A_i^0$ for $Z_i$. Distinct indices use disjoint colour pairs. At each auxiliary vertex choose any $b$ available colours. Adjacent auxiliary vertices have disjoint supports, hence their available sets are disjoint. At each $Q_x$ choose $\ell_x$ disjoint $b$-sets from the available colours. No additional edge has to be checked because the different cliques have no edges to one another or to the auxiliary vertices.
\end{proof}

In particular if all attached cliques are nonempty, the first inequalities force every integral point of the cube satisfying them to lie in $\C$, and the second exclude all of $\C$. The failure of ordinary colouring at the palette size is exactly the absence of an integral point. Lemma~\ref{lem:stability} was needed to quantify how far ordinary colouring must go above that size.

\subsection{A line segment of fractional solutions}

\begin{lem}\label{lem:segment}
If $x,y\in\C$ are distinct and $0\le\theta\le1$, then $z=\theta x+(1-\theta)y$ satisfies \eqref{eq:first}. Moreover, for all $v\in\C$,
\[
                 D(z,v)\ge\min\{\theta,1-\theta\}\delta,
\]
where $\delta$ is the minimum distance of $\C$.
\end{lem}
\begin{proof}
Both $x$ and $y$ disagree with every forbidden assignment somewhere on its support. The function $D_S$ is affine in its first variable, giving the first assertion. At least one of $x,y$ is distinct from $v$, hence contributes distance at least $\delta$ before multiplication by its coefficient.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:multiple}]
In Theorem~\ref{thm:cal} choose any distinct $x,y\in\C$. For $b\ge2$ set $\theta=\floor{b/2}/b$. Both coefficients are at least $1/3$. By Lemma~\ref{lem:segment} the point $z$ lies on the required grid and satisfies
\[
                     D(z,v)\ge\delta/3\ge\ell\ge\ell_v .
\]
Now Theorem~\ref{thm:grid} gives $\chi_b=2pb$. Since $\omega=2p$, equation \eqref{eq:frac} gives $\cf=2p$.
\end{proof}

For a single use of the palette, any valid word is blocked by its own clique. With two copies, the two different words supply disjoint sets of colours. A clique has access to the sum of the two supplies, and one of them suffices. This argument also explains the choice $6\ell$ in \eqref{eq:par}, which handles odd numbers of copies starting with three.

\subsection{Consequences for distributions of independent sets}

The multiple colouring has a useful interpretation in terms of vertex weights. Let $w:V(G)\to[0,\infty)$ and $w(X)=\sum_{v\in X}w(v)$. Choose one of the $4p$ colours of a two-fold colouring uniformly and take its colour class $I$. Each vertex belongs to exactly two classes, so
\[
       \Pr(v\in I)=\frac1{2p},\qquad
       \E w(I)=\frac{w(V(G))}{2p}.
\]
In particular for every induced subgraph $H$ of this graph and every nonnegative weight on $H$ there is an independent set of weight at least $w(V(H))/(2p)$. This remains true even when the weight is chosen after the graph and its two-fold colouring are fixed. In the opposite direction the uniform weight on the palette shows that the factor cannot be improved for all such weights.

For a vertex set $S$ containing $P$, if the induced graph $G[S]$ misses one of the attached cliques, then
\[
     \chi(G[S])=\cf(G[S])=\omega(G[S])=2p.
\]
In the whole graph only the first equality can fail, and it fails by the prescribed amount $d$. The equality on $G[S]$ uses the original edges in that set, so it is stronger than a statement about restricting one preselected colouring. Different sets $S$ can require different words.

\subsection{The effect of deleting several cliques}

There is a precise description even before taking the multiple colouring. Suppose all $\ell_x$ are positive and at most $\delta$. For $A\subseteq\C$ let
\[
              G_A=G\left[P\cup Z\cup U\cup\bigcup_{x\in A}Q_x\right].
\]
A $2p$-colouring of $G_A$ yields a valid word by reading $Z$. Its own clique must be absent, since the corresponding $R_x$ uses the whole palette. Conversely every $y\in\C\setminus A$ supplies such a colouring. Thus the set of words read from all these colourings is exactly $\C\setminus A$. If one vertex from each retained clique is kept instead of the entire clique, the very same description holds. In particular every proper subfamily of these constraints is compatible at the palette size, and retaining a single vertex of each clique already destroys compatibility.

For larger colour budgets there is a quantitative version. Suppose a subgraph formed by retaining the core and $m_x$ vertices of each $Q_x$ has a colouring with at most $2p+t$ colours. The word $x$ given by Lemma~\ref{lem:stability} for the core of that colouring satisfies
\[
                          m_x\le (K+1)t .
\]
Indeed \eqref{eq:cost} with $m_x$ in place of $\ell_x$ gives the same estimate as in Proposition~\ref{prop:global}. Thus to save an ordinary colour while leaving the core intact, some attachment has to be small on the scale of the remaining excess. This statement is uniform over all choices of the retained vertices.

\section{Connectivity, critical subgraphs and the number of edges}\label{sec:edges}

The examples have a large separating set in spite of the many cliques attached to one core. The separator determines the connectivity exactly. Counting incidences with it also gives order bounds for the number of edges needed for a given loss.

\subsection{Connectivity at the span value}

\begin{prop}\label{prop:kappa}
The graph of Theorem~\ref{thm:cal} has diameter two and
\[
                           \kappa(G)=2p .
\]
\end{prop}
\begin{proof}
The neighbourhood outside any $Q_x$ is $R_x$, a set of $2p$ vertices. Its deletion separates the nonempty $Q_x$ from the remaining $p$ palette vertices. Conversely delete fewer than $2p$ vertices. The remaining vertices of $P$ form a nonempty clique. The remaining part of $Z$ is either empty or connected to it. Indeed if both cliques were nonempty with no edge between them, there could be at most one surviving $z_i$ and at most two surviving palette vertices. This would require deleting at least $3p-3\ge2p$ vertices since $p\ge3$.

A vertex of $U$ for a support of size $w'$ has $2p-w'$ neighbours in $P$ and $w'$ in $Z$. A vertex of $Q_x$ has $p$ in each. Each therefore has a surviving neighbour in the connected part just described.

For the diameter, two attached vertices have a common neighbour in $Z$. Any other two nonadjacent vertices outside $P$ have a common neighbour in $P$, since each has at least $p$ such neighbours and at least one has more than $p$. Here we used $p>3$. A vertex outside $P$ reaches every vertex of $P$ in at most two steps. The graph is not complete.
\end{proof}

In particular the single path and cycle losses occur even when $\kappa=\omega=\cf=\pi_h$. For $h\le d^A$ and any fixed $A>0$, \eqref{eq:palettelen} at $b=1$ gives $p=O_A(d)$, while \eqref{eq:psize} gives $p=\Omega(d)$. Hence in this range the connectivity and the excess of chromatic number over connectivity are both of order $d$.

\subsection{Prescribing the connectivity scale}

The same construction permits one to set a much larger common value of $\kappa$ and $\omega$ while keeping the defect. A naive join with a large clique can destroy the loss by providing many additional paths between attached cliques. We count those paths before taking the join.

\begin{prop}\label{prop:join}
There is an absolute constant $C$ such that for integers $r,h,d$, if $h,d\ge1$ and
\[
                  r\ge C d\left(1+\frac{\log(1+h)}{\log(d+1)}\right),
\]
then some graph $G'$ satisfies
\[
     \kappa(G')=\omega(G')=\psi(G')=\pi_h(G')=\cf(G')=r,\qquad
                           \chi(G')=r+d
\]
and has order $O(d(r+h))$. Also $\chi_m(G')=mr$ for every $m\ge2$.
\end{prop}

\begin{proof}
Use Theorem~\ref{thm:cal} with $b=1$ and $h+r$ walks. For large enough absolute $C$ the resulting $2p$ is at most $r$. To check this, let $u=r/d$, $v=1+\log(1+h)/\log(d+1)$. Bound
\begin{align*}
 1+\frac{\log(1+h+r)}{\log(d+1)}
    &\le v+\frac{\log(1+r)}{\log(d+1)}\\
    &\le v+1+\frac{\log(1+u)}{\log2}.
\end{align*}
If the constant in the upper bound for $2p/d$ from \eqref{eq:palettelen} is $C'$, then $u\ge Cv$ gives $C'(v+1)\le u/2$ for $C\ge4C'$. Increasing $C$ also ensures $C'\log(1+u)/\log2\le u/2$ for all $u\ge C$. This proves the claim.

Join the graph to a complete graph on $j=r-2p$ new vertices, making every new vertex universal. The chromatic number and clique number increase by $j$. Every $m$-fold colouring requires $mj$ additional colours and that many suffice. Equation \eqref{eq:frac} gives the fractional assertion. A separating set must include every new vertex, and deletion of these and one old set $R_x$ suffices, proving the connectivity assertion.

Removing the new vertices from at most $h$ disjoint paths leaves at most $h+j$ disjoint paths in the old graph. Thus their original union spans a graph of chromatic number at most $2p+j$. If $r$ is odd, a clique of order $r$ supplies the odd cycle. If $r$ is even, begin with the cycle on $P$ and one marker in Lemma~\ref{lem:cyclepalette} and insert the $j$ new vertices along one edge, preserving odd length. Its span contains the clique of order $r$. Finally the order is $O(d^2+d(h+r)+j)=O(d(r+h))$.
\end{proof}

\subsection{Edges and criticality}

Write $E_\lambda(d)$ for the minimum number of edges of a graph with $\chi-\lambda\ge d$, using infinity if there is no graph. Among graphs with a given chromatic number $k$ choose an induced subgraph minimal with chromatic number $k$. Deleting any one of its vertices reduces the chromatic number to $k-1$. Its minimum degree is at least $k-1$, since otherwise a $(k-1)$-colouring after a deletion would extend. Any monotone span parameter can only decrease in passing to this subgraph.

\begin{thm}\label{thm:edges}
For $h\ge1$ and $d\ge2$,
\[
 \begin{aligned}
  E_{\pi_h}(d)&=\Omega(d^3+d^2h),\\
  E_{\pi_h}(d)&=O\left((d^3+d^2h)
                 \left(1+\frac{\log(1+h)}{\log(d+1)}\right)\right).
 \end{aligned}
\]
Both bounds hold for $\psi_h$ if $d\ge3$. In particular for fixed $A>0$ and $h\le d^A$ the least number of edges is $\Theta_A(d^3+d^2h)$ in either stated range.
\end{thm}

\begin{proof}
Pass to the critical induced subgraph. Its order is $\Omega(d^2+dh)$ by Theorem~\ref{main:packing}, and its minimum degree is at least $d-1\ge d/2$. This proves the lower estimate.

For the upper estimate take Theorem~\ref{thm:cal} at $b=1$. The core contributes at most $(95p)^2/2$ edges. Each attached vertex has degree at most $2p+\ell-1$, so the total number of edges is at most
\[
                         (95p)^2/2+n(2p+\ell).
\]
Since $n\ge2p$ and $p\ge\ell$, this is $O(np)$. Use \eqref{eq:cal} and \eqref{eq:palettelen}.
\end{proof}

For a single path one can invert the edge bound as before. The largest loss for graphs with at most $m$ edges is $\Theta(m^{1/3})$ as $m$ grows, and the same holds for odd cycles. The lower bound on the number of edges also explains why taking large numbers of isolated vertices cannot improve this comparison.

There are vertex-critical examples with the same orders of growth. In the construction with $b=1$ choose a critical induced subgraph $H$ retaining $\chi(G)$. It retains every attached vertex by Lemma~\ref{lem:trim}. Its loss for $\pi_h$ is at least $d$, and $|V(H)|=\Theta(d^2+dh)$ by the order theorem. Its multiple colouring numbers satisfy $\chi_m(H)\le 2pm$ for $m\ge2$ by restriction, so
\[
                         \chi(H)-\cf(H)\ge d .
\]
No equality of the clique numbers of $H$ and $G$ is needed for these conclusions.

\section{How many paths first see the gap?}\label{sec:first}

The parameter $h$ in Theorem~\ref{main:packing} is an input. For the actual graphs it is also possible to estimate the least number of paths that see any loss of the palette colouring. This is within a constant of the number needed to cover the entire graph, even when the number of colours in the gap is arbitrarily large.

\subsection{The vertices available between cliques}

Consider a graph of Theorem~\ref{thm:cal}, with the choices made in its proof. Let
\[
                 T=\bigcup_{x\in\C}R_x,\qquad t=|T|.
\]
All vertices of $Z$ lie in $T$, but some palette vertices may be absent. In a block \eqref{eq:block} the positions with first coordinate zero have value zero in every word. Every other position takes zero and one equally often, as the linear forms run over all choices. This remains true in the product of blocks. Thus for each position either one or both palette vertices belong to $T$. Every vertex of $T$ is adjacent to all vertices of at least $M/2$ of the attached cliques.

In particular $2p\le t\le3p$. More precisely, if the block dimensions are $e_1,\ldots,e_j$, the number of positions with forced value zero equals $\sum_{i=1}^j P_0/2^{e_i}$. Hence
\[
                            t=3p-\sum_{i=1}^j P_0/2^{e_i}.
\]
The graph on all remaining core vertices can be partitioned into a bounded number of paths. Indeed, an independent set in $U$ has supports that are pairwise intersecting. If it is nonempty, choose one support $S$. Every member meets this support, and at most $fD$ vertices of $U$ can involve a given position. Consequently
\[
        \alpha(G[U])\le wfD=276,\qquad
        \alpha(G[P\cup Z\cup U])\le278.
\]
The bound for $U$ uses the maximum of four forbidden assignments per test including repeated occurrences. The two cliques $P,Z$ contribute at most one each.

\subsection{Two thresholds for paths}

Let $\tau(G)$ be the minimum number of disjoint paths whose union covers $V(G)$. For $0\le j<d$, define
\[
                   H_j(G)=\min\{h\ge1:\pi_h(G)>2p+j\}.
\]
These integers are defined since $\chi(G)=2p+d$ and singletons are paths.

\begin{thm}\label{thm:jump}
For the calibrated graphs and every $0\le j<d$,
\[
                   M-t\le H_j(G)\le\tau(G)\le M-t+277 .
\]
Consequently increasing the number of paths by at most $278$ from a value where their union always spans a $2p$-colourable graph can suffice to recover the entire chromatic number.
\end{thm}

\begin{proof}
Deleting $T$ from a union of $h$ disjoint paths leaves at most $h+t$ runs. A run meeting an attached clique stays in that clique. If $h<M-t$ an attachment is missed and the canonical colouring for its word applies. This gives the lower bound. Clearly $\tau(G)$ is an upper bound for all $H_j(G)$.

For the last inequality we need $M\ge4t$. This follows from the choices in Section~\ref{sec:calibration}, since
\[
          4t\le12p\le108P_0g+12h/b
                 \le108(P_0bg+h)\le M.
\]
For each vertex of $T$ choose two different adjacent cliques not previously chosen. This can be done greedily. The vertex has at least $M/2\ge2t$ choices and at most $2(t-1)$ have been used. Join a spanning path in the first clique to a spanning path in the second by the chosen vertex. All these paths are disjoint. Taking one path on each unused clique gives $M-t$ paths covering the attachments and $T$. The remaining vertices belong to $U$ or the clique $P\setminus T$. Their independence number is at most $277$. Lemma~\ref{lem:pathcover} finishes the cover.
\end{proof}

Since $M>3p+h$ at the input scale the value $M-t-1$ in the last assertion is positive. The $278$ does not change with the defect, the number of allowed paths or the choice of block sizes. The estimate for the threshold also gives
\[
                       M\le\alpha(G)\le M+278 .
\]
For the lower bound take one vertex in each attachment. For the upper bound each attachment contributes at most one and the core has independence number at most $278$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[thick,every node/.style={font=\small}]
\foreach \i in {0,...,5}{
  \draw[ink,fill=ink!6,rounded corners=3pt] (1.9*\i,0) rectangle (1.9*\i+1.25,.95);
  \foreach \x in {.25,.62,1}{
    \fill[ink](1.9*\i+\x,.475)circle(2pt);}
  \draw[ink](1.9*\i+.25,.475)--(1.9*\i+1,.475);}
\foreach \i in {0,2}{
 \draw[sea,very thick](1.9*\i+1,.475)--(1.9*\i+1.57,2.1)--(1.9*\i+2.15,.475);
 \fill[sea](1.9*\i+1.57,2.1) circle(3.5pt);}
\node[sea]at(3.47,2.75){vertices of $T$};
\node[ink,below]at(3.47,-.18){paired cliques};
\node[ink,below]at(9.18,-.18){single cliques};
\end{tikzpicture}
\caption{The path cover in Theorem~\ref{thm:jump}. Only edges used by the paths are drawn. Each selected core vertex reduces the number of required paths by one.}
\end{figure}

\subsection{A bound on all intermediate spans}

For any graph of chromatic number $Q$ let $\rho_j$ be the least order of an induced subgraph of chromatic number at least $Q-j$, for $0\le j<Q$. In a calibrated graph an induced subgraph of chromatic number at least $2p+u$, with $1\le u\le d$, must contain at least $u$ vertices in every attached clique. Indeed after deleting any one clique the rest is $2p$-colourable, even if the full core and all other cliques are restored. Thus
\begin{equation}\label{eq:mass}
                          \rho_{d-u}\ge M u.
\end{equation}
When $u=d$, Lemma~\ref{lem:trim} gives the sharper conclusion that every attached vertex must be present.

Combining the two arguments, for all $h'$ and $v$ the largest chromatic number on the union of $h'$ disjoint paths with at most $v$ vertices in total is at most
\[
  \begin{cases}
    2p & h'<M-t,\\
    2p+\min\{d,\floor{v/M}\} & h'\ge M-t.
  \end{cases}
\]
One constraint is on the number of times the union can enter the attached part, the other on its total number of vertices. The second bound holds without any path assumption. For $v< M$ this implies that every induced graph of order at most $v$ admits a palette colouring.

The same reasoning describes sensitivity to deleting vertices. If one deletes a set $A$ and aims for $\chi(G-A)\le2p+j$ while keeping the whole core, the last assertion of Section~\ref{sec:multiple} requires deleting at least $\ell_x-(K+1)j$ vertices from some $Q_x$. At $j=0$ one entire clique must be deleted and that condition suffices. These estimates use the distinction between the number of attachments and their individual sizes.

\section{Repeated visits and bounded degree forests}\label{sec:walk}

We now allow a vertex to be used more than once. The growth cost of an extra visit differs from that of an extra path. Repeated visits allow many more entrances into attached cliques even from one walk. Conversely they allow a spanning walk on a graph that need not have a Hamilton path.

\subsection{Two span parameters}

For integers $b,h\ge1$ write $W_{b,h}(G)$ for the largest chromatic number induced by the union of at most $h$ walks in which each vertex occurs at most $b$ times in total. Repetitions are counted as occurrences in linear lists, with consecutive entries adjacent. In particular $W_{1,h}=\pi_h$.

For $a\ge2$, let $T_{a,h}(G)$ be the largest chromatic number induced by a set admitting a spanning forest of maximum degree at most $a$ with at most $h$ components. Isolated vertices count as components. Equivalently one can allow any spanning graph of degree at most $a$ and at most $h$ components, by taking a spanning tree of each component. We have $T_{2,h}=\pi_h$.

The relation between degree bounds on trees and visit bounds on closed walks is classical. See Jackson and Wormald \cite{jw}. We include the short argument for lists of possibly overlapping open walks.

\begin{lem}\label{lem:walktree}
For $a\ge2$,
\[
                  W_{a-1,h}\le T_{a,h}\le W_{a,h}.
\]
\end{lem}
\begin{proof}
Read the lists in order. Each time a vertex appears for the first time, keep the edge from its predecessor if it has one in that list. The resulting directed graph has indegree at most one, and all edges point towards a later first occurrence. There is no undirected cycle either, since its last vertex in the order of first appearance would have two incoming edges. Roots must occur first in a list, so there are at most $h$ components. Each occurrence of a vertex provides at most one outgoing edge. With $a-1$ occurrences the degree is thus at most $a$.

Conversely double each edge of a nontrivial tree and take an Euler tour. Regard the tour as a cyclic list, so a vertex occurs as often as its degree in the original tree. Cutting this list at any gap gives a linear walk on the same vertex set with unchanged multiplicities. Singleton trees use one occurrence. Disjointness of the trees proves the second inequality.
\end{proof}

\subsection{A walk criterion from independence}

\begin{lem}\label{lem:walkcrit}
If $H$ is a connected graph of order at least two and $\alpha(H)\le b\kappa(H)$, there is a walk covering all of $H$ with at most $b$ occurrences of each vertex.
\end{lem}
\begin{proof}
Replace each vertex of $H$ by a clique of order $b$ and each edge by all edges between the corresponding cliques. Call the graph $H'$. Its independence number is $\alpha(H)$ by projection and by choosing representatives. Its connectivity is at least $b\kappa(H)$. Indeed deleting fewer than this many vertices removes fewer than $\kappa(H)$ entire cliques, so the graph of surviving labels is connected and its replacement by nonempty cliques remains connected.

Except for order two, $H'$ has a Hamilton cycle by Lemma~\ref{lem:succ} if its connectivity is at least two. If the lower bound $b\kappa(H)$ is one, the hypothesis gives independence number one, so $H'$ is complete. In all cases a Hamilton path exists. Project its ordered vertices to their labels in $H$ and compress each consecutive run of the same label to one occurrence. This gives the desired walk.
\end{proof}

\begin{prop}\label{prop:walkalpha}
If $t$ is an integer and $\chi(G)-W_{b,1}(G)\ge t\ge1$, then
\[
                           \alpha(G)> b\ceil{t/3}.
\]
\end{prop}
\begin{proof}
Set $k=\floor{(t-1)/3}$, so $k+1=\ceil{t/3}$. If $k=0$, take a connected component $H$ of full chromatic number. It has at least two vertices because the loss is positive.

Otherwise $Q=\chi(G)\ge t\ge3k+1$. Theorem~\ref{thm:conn} gives an induced $(k+1)$-connected graph $H$ of chromatic number at least $Q-2k+2$. In either case $\chi(H)>Q-t$ and $\kappa(H)\ge k+1$. If $\alpha(G)\le b(k+1)$, Lemma~\ref{lem:walkcrit} would cover $H$ by one allowed walk. Its span would have chromatic number greater than $Q-t$, contradicting the hypothesis.
\end{proof}

\subsection{Order as a function of the visit budget}

\begin{thm}\label{thm:walk}
For integers $b,h,d\ge1$ one has
\begin{align}
 M_{W_{b,h}}(d)&\ge
       \max\{d(h+1),\,b d(d+1)/6\},\label{eq:walklow}\\
 M_{W_{b,h}}(d)&\le
       C_0\left[b d^2\left(1+\frac{\log b}{\log(d+1)}\right)
                          +dh\right].\label{eq:walkhigh}
\end{align}
Thus for every fixed $A>0$, uniformly when $b\le(d+1)^A$,
\[
                     M_{W_{b,h}}(d)=\Theta_A(bd^2+dh).
\]
For $2\le a\le(d+1)^A$ one also has
\[
                     M_{T_{a,h}}(d)=\Theta_A(ad^2+dh).
\]
\end{thm}

\begin{proof}
A positive loss for $W_{b,h}$ implies one for $\pi_h$. It therefore forces $\alpha\ge h+1$. A loss of $t$ also gives a loss of at least $t$ for $W_{b,1}$. Use Proposition~\ref{prop:walkalpha} and sum both lower bounds over $d$ independent set deletions. The sum of $bt/3$ is $b d(d+1)/6$. This proves \eqref{eq:walklow}. The upper bound is Theorem~\ref{thm:cal}. Use Lemma~\ref{lem:walktree} and $a-1\ge a/2$ for the statement about forests.
\end{proof}

For one walk, a common way of expressing the estimate is to let the number of visits grow with the order of the graph. For fixed $0\le\gamma<1$ and $b=\floor{N^\gamma}$, Theorem~\ref{thm:walk} gives
\begin{equation}\label{eq:gamma}
                     F_{W_{b,1}}(N)=\Theta_\gamma(N^{(1-\gamma)/2}).
\end{equation}
The upper bound follows from \eqref{eq:walklow} since $b\ge N^\gamma/2$. For the lower bound take $d=\floor{\eta N^{(1-\gamma)/2}}$ for a small fixed $\eta>0$. For all sufficiently large $N$ depending on $\eta,\gamma$, $\log(d+1)\ge(1-\gamma)\log N/4$. Hence the parenthesis in \eqref{eq:walkhigh} is at most $1+4\gamma/(1-\gamma)$. Choose $\eta$ so that the first term including $C_0$ is at most $N/2$. The second is $o(N)$. The same argument works for the maximum degree $\max\{2,\floor{N^\gamma}\}$ in the one-tree problem.

A bound solely on the number of walks could never give \eqref{eq:gamma} when vertices may be repeated freely. In any connected graph, traversing a doubled spanning tree covers the whole graph. The contribution of the parameter $b$ is therefore essential.

\section{A logarithmic cost for many visits}\label{sec:critical}

For fixed $d$ and large visit bound $b$, the term $bd^2$ alone is insufficient. In this case the obstruction comes from a cut in a critical graph and the number of different components that can be essential at the same cut.

\subsection{Two counts at a cut}

A graph is $k$-critical here if its chromatic number is $k$ and every proper induced subgraph is $(k-1)$-colourable. Such a graph is connected. Let $H$ be $k$-critical with $k\ge2$. Fix a nonempty set $S$ of size $s$ and write $m$ for the number of components of $H-S$. The Bell number $\mathsf B_s$ is the number of partitions of an $s$-element set.

\begin{lem}\label{lem:cut}
With the above notation,
\[
                        m\le\mathsf B_s\le s^s.
\]
For a positive integer $l$, the number of components with at most $l$ vertices is at most
\[
                      \sum_{j=1}^l 2^{sj+\binom j2}.
\]
\end{lem}

\begin{proof}
For each component $D$ fix a $(k-1)$-colouring of $H-V(D)$. Its restriction to $S$ cannot extend to a $(k-1)$-colouring of $H[S\cup V(D)]$. If it did, we could combine the two colourings. But this restriction does extend over every other component. Restrictions giving the same partition of $S$ into colour classes differ by a permutation of the available colours, including unused colours if necessary. They have the same extension possibilities. Thus different omitted components give different partitions. Mapping each element to the least element of its part in a fixed ordering gives $\mathsf B_s\le s^s$.

Also two components cannot be isomorphic by a bijection preserving their neighbourhoods in $S$ vertex by vertex. Extension over one would then give extension over the other. For components of order $j$, give their vertices labels $1,\ldots,j$ in any way. There are at most $2^{\binom j2}$ internal graphs and $2^{sj}$ choices of the neighbourhoods. This proves the second bound.
\end{proof}

The first count is useful for large components. The second count limits how many components can have small order simultaneously. Using just one of these counts would lose a logarithmic factor in the fixed-loss estimate below.

\subsection{A sufficient condition for a bounded degree tree}

We use the following theorem of Win \cite{win}, in its component form. See also the treatment of trees and walks by Ellingham and Zha \cite{ez}.

\begin{thm}[Win]\label{thm:win}
If $b\ge3$ and a connected graph $H$ satisfies
\[
            c(H-S)\le(b-2)|S|+2\qquad\text{for every }S\subseteq V(H),
\]
then $H$ has a spanning tree of maximum degree at most $b$.
\end{thm}

Suppose $\chi(G)>W_{b,1}(G)$ with $b\ge4$. Take a $k$-critical induced subgraph $H$ with $k=\chi(G)$. Since a spanning tree of maximum degree at most $b$ would give a covering walk by Lemma~\ref{lem:walktree}, Theorem~\ref{thm:win} supplies a nonempty $S$ with
\begin{equation}\label{eq:cutlarge}
                   m>(b-2)s+2\ge bs/2+2 .
\end{equation}
In particular $m>b/2$. By Lemma~\ref{lem:cut}, $s\log s\ge\log m$. Each component of $H-S$ supplies one vertex of an independent set, so
\begin{equation}\label{eq:bellbound}
 \alpha(G)\ge m
     =\Omega\left(\frac{b\log(b+1)}{\log(2+\log(b+1))}\right).
\end{equation}
Indeed if $s\le\log(b+1)$ then $s\log(2+\log(b+1))\ge\log(b/2)$. For larger $s$ the necessary lower bound on $s$ already holds. All constants here are absolute.

\begin{prop}\label{prop:loglower}
There is an absolute $c>0$ such that for all $d,b,h\ge1$,
\[
 M_{W_{b,h}}(d)\ge
 c\left[bd^2+dh+b\log(b+1)+
      \frac{bd\log(b+1)}{\log(2+\log(b+1))}\right].
\]
The same estimate with $a$ in place of $b$ holds for $T_{a,h}$ when $a\ge2$.
\end{prop}

\begin{proof}
The first two terms follow from Theorem~\ref{thm:walk}. For $b\ge4$ the last term follows by applying \eqref{eq:bellbound} at each of $d$ maximum independent set deletions. At every such step the loss is positive, so a fresh critical graph can be used. For bounded $b$ the first term also pays for the last.

It remains to obtain the term $b\log(b+1)$. Use just the first critical graph and the cut in \eqref{eq:cutlarge}. Order the $m$ component sizes increasingly and let $l$ be the size at index $\ceil{m/2}$. At least $m/2$ components have order at most $l$, and at least $m/2$ have order at least $l$. We claim
\begin{equation}\label{eq:sl}
                             sl\ge c'\log(b+1)
\end{equation}
for an absolute $c'>0$. If $l\ge s$, use $sl\ge s^2\ge s\log s\ge\log m$. Otherwise Lemma~\ref{lem:cut} gives
\[
      m/2\le l\,2^{sl+\binom l2},\qquad
      \log_2 m\le 1+\log_2 l+sl+l^2/2\le4sl
\]
because $1\le l<s$. This proves \eqref{eq:sl} by \eqref{eq:cutlarge}. The large half of the components now gives
\[
                     n\ge ml/2\ge bsl/4 .
\]
This proves the claimed logarithmic lower bound. A common constant can be used by taking the maximum of the individual lower bounds and comparing it with their sum. For the forest assertion apply Lemma~\ref{lem:walktree} to $b=a-1$. All logarithmic factors at $a-1$ and $a$ are comparable by absolute constants.
\end{proof}

\begin{cor}\label{cor:fixed}
For every fixed integer $d\ge1$, uniformly in $b,h\ge1$,
\[
                     M_{W_{b,h}}(d)=\Theta_d(b\log(b+1)+h).
\]
For $T_{a,h}$ the same conclusion holds with $a\ge2$ replacing $b$.
\end{cor}
\begin{proof}
Combine Proposition~\ref{prop:loglower} with \eqref{eq:walkhigh} and Lemma~\ref{lem:walktree}.
\end{proof}

At $d=1$ this gives the order of the largest visit budget needed to see the whole chromatic number. In the following formulation there is no restriction on $d$ in the input graph. Let $B(N)$ be the least integer $b\ge1$ such that $W_{b,1}(G)=\chi(G)$ for every graph of order at most $N$. This value exists, since a traversal of a spanning tree on a component of maximum chromatic number suffices for $b\ge N$. Then
\[
                              B(N)=\Theta(N/\log N)
\]
as $N\to\infty$. Indeed $B(N)$ is the first $b$ for which $M_{W_{b,1}}(1)>N$. For $b$ a fixed positive constant times $N/\log N$, rounded to an integer, the quotient $b\log(b+1)/N$ tends to that constant. Apply Corollary~\ref{cor:fixed} with small and large constants. The corresponding universal degree threshold for spanning trees of a full-chromatic subgraph has the same order.

\section{Shorter palettes by sharing pairs of colours}\label{sec:short}

The order bound \eqref{eq:walkhigh} is strongest for moderate visit budgets. The source of its extra factor is visible in the code. A new block of order $d$ encodes only order $\log(d+1)$ additional bits. We now give an alternative construction in which every additional bit costs a bounded number of palette colours. It extends the sharp order estimate to visit budgets exponential in $d$.

\begin{thm}\label{thm:short}
There is an absolute constant $C$ such that for all positive integers $b,h,d$ there is a connected graph with
\begin{align}
 n&\le C\bigl[bd(d+\log(b+1))+dh\bigr],\label{eq:shortorder}\\
 \chi(G)-d&=\omega(G)=\psi(G)=W_{b,h}(G)
                  \le C(d+\log(b+h)).\label{eq:shortspan}
\end{align}
One may also require $\chi_j(G)=j\omega(G)$ simultaneously for all $j\ge2$.
\end{thm}

The difference from Section~\ref{sec:graph} is that many positions can now use the same pair of palette colours. Only a small sample of the positions is used for the attachments. The other positions help test the sample. We permit a large number of them, but none has an edge to an attached clique. The challenge is to prevent a single new colour from corrupting too many of the sampled bits.

\subsection{Sampled evaluations of a linear map}

Take an integer $k\ge3$ and put
\[
              m=12012(d+k),\qquad \ell=1001d.
\]
Split $k=e_1+e_2+e_3$ into three positive integers differing by at most one. Each part gives one block in the following construction. We use $e$ to denote its dimension, $E=\F_2^e$, $s=2^e$ and $L=s^2$. In this section $L$ is a multiplicity of tests, separate for each block.

\begin{lem}\label{lem:sample}
There is a list $x_1,\ldots,x_m$ in $E$ such that for every nonzero linear map $l:E\to\F_2$ at least $m/4$ of the values $l(x_i)$ are one.
\end{lem}
\begin{proof}
Choose independently and uniformly with replacement. For one nonzero map the sum $X$ of the values has $\E 2^{-X}=(3/4)^m$. Thus
\[
 \Pr(X<m/4)\le(2^{1/4}\cdot3/4)^m<(9/10)^m.
\]
There are fewer than $2^k$ nonzero maps. Since $(9/10)^{10}<1/2$ and $m\ge10k$, the probability of any failure is less than one.
\end{proof}

Use $m$ distinguished bits $v_i$ intended to represent $l(x_i)$. In addition use $mL$ auxiliary bits
\[
              w(u,y,j),\qquad (u,y,j)\in E^2\times[m].
\]
Apply all the row and parity tests of Section~\ref{sec:blocks} to this array with $m$ repetitions. Lemma~\ref{lem:repair} applies with length $mL$ because the proof needs only a positive integer repetition count. The allowed arrays give $w(u,y,j)=l(u)$. For each $i$ impose the $L$ further tests
\begin{equation}\label{eq:read}
           v_i+w(y,z,i)+w(x_i+y,z,i)=0
                    \qquad (y,z\in E).
\end{equation}
Equal terms cancel. Each auxiliary bit occurs at most twice in these new equations, once in each of the last two slots. Thus its total incidence is at most $25$. Each distinguished bit occurs in exactly $L$ equations.

\begin{lem}\label{lem:samplecorrect}
If $u$ tests fail in this block, one can change at most $5u/L$ distinguished bits and then fill the auxiliary positions to pass every test. The distinguished words that can pass are exactly the lists of evaluations in Lemma~\ref{lem:sample} as $l$ ranges over all linear maps.
\end{lem}
\begin{proof}
First correct the array at cost at most $2u$ by Lemma~\ref{lem:repair}. At most $4u$ additional equations in \eqref{eq:read} can fail. In the corrected array the sum of the two entries of any such equation is $l(x_i)$, including when $x_i=0$. Thus every incorrect distinguished bit accounts for $L$ failures among at most $5u$. Change just those bits. This also gives the asserted description of the valid lists.
\end{proof}

\subsection{Grouping the positions}

Give the distinguished bits of each block $m$ separate indices. Give its auxiliary bits a further $m$ indices, with reuse subject to the following two restrictions.
\begin{enumerate}
\item No test has two positions of the same index after cancellations.
\item At most $2L$ auxiliary bits have a given index.
\end{enumerate}
To see this is possible, form a graph joining two auxiliary bits when they belong to the same test. Its maximum degree is at most $2\cdot25=50$. Give indices in any order, avoiding indices of earlier neighbours and those already used $2L$ times. Fewer than $m/2$ indices are full before any assignment, and $m>100$.

Call all positions of one index a group. A group meets at most $50L$ test occurrences, by the second restriction and the incidence bounds. The three blocks use separate sets of indices. Together they have $p=6m$ groups. The total number of distinguished positions is $3m$. Their valid words, concatenated from the blocks, satisfy
\begin{equation}\label{eq:shortcode}
                M=2^k,\qquad \delta\ge m/4\ge3\ell.
\end{equation}
Indeed a difference in any block is a nonzero linear map there and is detected by Lemma~\ref{lem:sample}. The auxiliary array extending each such distinguished word is unique.

\subsection{Graph and stability estimate}

Make the palette clique $P$ on the $2p$ vertices $a_g^0,a_g^1$, one pair for each group $g$. Make a marker for every position, both distinguished and auxiliary. A marker in group $g$ sees all of $P$ except the pair for $g$. Join two markers exactly when their groups are different. In particular every two distinguished markers are adjacent.

For each test occurrence and each of its forbidden assignments $\beta$ on the actual support $S$, make a vertex with the following adjacencies. If $g(i)$ denotes the group of position $i$, its non-neighbours in $P$ are exactly
\[
                     \{a_{g(i)}^{\beta_i}:i\in S\}.
\]
Its marker neighbours are exactly the markers of $S$. Join two test vertices if and only if the sets of groups of their supports are disjoint. This completes the core.

Each full valid assignment colours the core in the palette. Use the bit of a marker to choose a colour of its pair. Different markers within a group can make different choices, since there are no edges between them. At a test vertex use the indicated palette colour of a position disagreeing with the forbidden assignment. No other marker neighbour can use this colour, by the first restriction on groups. The test-to-test edges are proper by their definition.

\begin{lem}\label{lem:share}
In any core colouring using $2p+t$ colours, read the bit of every marker coloured from the palette. Fill other positions arbitrarily. The resulting distinguished word is at distance at most $1000t$ from a valid distinguished word.
\end{lem}
\begin{proof}
Write $L_j=2^{2e_j}$ for the multiplicity in block $j$. Count each failure in block $j$ with weight $1/L_j$. Each group meets tests of total weight at most $50$.

There are at most $t$ groups containing a marker outside the palette. One such marker from each of these groups gives a clique coloured from the extra colours. Charge every failure touching any of these groups a total of at most $50t$ over all blocks.

Each remaining failure has a test vertex for the assignment just read, and all its available palette colours are blocked. Take a maximal sublist of these failures with pairwise disjoint group sets. Their vertices form a clique using extra colours, so there are at most $t$ members in the sublist. Their at most $3t$ groups meet all remaining failures. The total weight of these failures is at most $150t$. If $u_j$ denotes the number of all failures in block $j$ then
\[
                         \sum_{j=1}^3 u_j/L_j\le 200t.
\]
Lemma~\ref{lem:samplecorrect} bounds the total change on distinguished positions by five times this sum.
\end{proof}

\subsection{Attachments and order}

For each valid distinguished word $x$ add a clique $Q_x$ of order $\ell$. Its neighbourhood outside the clique consists of
\begin{itemize}
\item all distinguished markers,
\item $a_{g(i)}^{1-x_i}$ for each distinguished position $i$,
\item both palette vertices for every auxiliary group.
\end{itemize}
There are no other edges incident with the attached cliques. In particular the number of possible entry vertices outside them is at most $2p+3m=15m$.

With the canonical colouring for a distinguished word $y$, the number of palette colours absent from the neighbourhood of $Q_x$ is exactly $\Ham(x,y)$. For an arbitrary colouring from $2p+t$ colours, that neighbourhood uses at least $2p-\Ham(x,y)$ colours, where $y$ is the filled distinguished word. As in \eqref{eq:cost}, a marker outside the palette contributes a distinct extra colour in place of a palette colour. The auxiliary groups contribute both palette colours each. By Lemma~\ref{lem:share} there is a clique with at most $1001t$ colours available. Therefore $t\ge d$.

By \eqref{eq:shortcode} the canonical colouring for $y$ extends to every attached clique except $Q_y$. Trim the cliques as in Lemma~\ref{lem:trim} to obtain chromatic number exactly $2p+d$. The graph stays connected since every vertex outside $P$ has a palette neighbour. Provided
\begin{equation}\label{eq:shortmany}
                            2^k>15mb+h,
\end{equation}
every allowed union of walks misses at least one clique by the same cutting argument as in Lemma~\ref{lem:miss}. The entire palette belongs to an odd cycle, by inserting one distinguished marker between two consecutive palette vertices of another group. Thus the first three quantities in \eqref{eq:shortspan} are equal.

For a $j$-fold colouring with $j\ge2$, use $j$ disjoint copies of the palette. Colour the core canonically in $\floor{j/2}$ copies for one word and the remaining copies for a different word. For each attached clique, at least $\floor{j/2}$ copies make at least $\delta$ colours available. Since $\floor{j/2}\delta\ge j\ell$, these supply the necessary disjoint sets. This proves the multiple colouring assertion.

It remains to choose $k$ and count the vertices. Each block has $m$ distinguished bits and $mL_j$ auxiliary bits. The number of tests there is at most $24mL_j$, since the row and parity tests together have incidence at most $23$ per auxiliary position, and \eqref{eq:read} adds $mL_j$ tests. With at most four forbidden assignments per test the entire core has order
\[
                O(m\,2^{2k/3})=O(d\,2^k).
\]
Here $e_j\le k/3+1$ and $(1+k)2^{-k/3}$ is bounded. The split into three blocks ensures this last absorption even when $k$ is much larger than $d$. Including the cliques still gives order $O(d\,2^k)$.

Put $S=d+\log_2(b+1)$, $Y=bS+h$ and choose
\[
                      k=\ceil{\log_2(C_*Y)}
\]
with a sufficiently large absolute $C_*\ge8$. Since $\log_2 u\le u$ for $u\ge1$,
\[
      k\le 1+\log_2 C_*+\log_2 b+S+h/b
        \le (3+\log_2 C_*)S+h/b .
\]
Thus $15mb+h\le [15\cdot12012(4+\log_2 C_*)+1]Y$. Choose $C_*$ larger than the bracket, proving \eqref{eq:shortmany}. Since $2^k<2C_*Y$ the order bound follows. Finally $Y\le (b+h)(S+1)$, giving $m=O(d+\log(b+h))$ and completing the proof of Theorem~\ref{thm:short}.

\begin{cor}\label{cor:exponential}
For each fixed $A>0$, uniformly for $b\le\exp(Ad)$,
\[
                       M_{W_{b,h}}(d)=\Theta_A(bd^2+dh).
\]
The corresponding estimate holds for $T_{a,h}$ with $2\le a\le\exp(Ad)$.
\end{cor}
\begin{proof}
Use \eqref{eq:walklow}, \eqref{eq:shortorder} and Lemma~\ref{lem:walktree}.
\end{proof}

Beyond this range, comparison with Proposition~\ref{prop:loglower} leaves a ratio at most a constant times $\log(2+\log(b+1))$ between the order bounds. The loss of this factor occurs in passing from partitions of a cut to a lower bound on the size of the cut.

\subsection{Edges and connectivity with the shorter palette}

We can retain the small palette and reduce the number of edges in the core. This extends the range of uniformity in Theorem~\ref{thm:edges}.

\begin{cor}\label{cor:shortedges}
For all $d,h\ge1$,
\[
                 E_{\pi_h}(d)\le C d(d+h)(d+\log(1+h))
\]
with an absolute $C$. The same is true of $E_{\psi_h}(d)$. In particular the estimates $\Theta_A(d^3+d^2h)$ in Theorem~\ref{thm:edges} hold throughout the range $h\le\exp(Ad)$, subject to the same lower limits on $d$.
\end{cor}

\begin{proof}
Use $b=1$ in the proof of Theorem~\ref{thm:short}, splitting $k$ into six positive parts as equal as possible. To do this take $C_*\ge64$ and replace $15$ by $30$ in the condition on $C_*$. Now $k\ge6$, there are $p=12m$ groups, and there are $6m$ distinguished positions. The proof of Lemma~\ref{lem:share} sums the weights over six blocks, with no change to the bound, since a group is still used in just one block. The entry set has size at most $30m$ and $M=2^k>30m+h$ as required.

The core now has order $O(m\,2^{k/3})$ since each $e_j\le k/6+1$. Its edges number at most
\[
                  O(m^2\,2^{2k/3})=O(d^2\,2^k)
\]
using the boundedness of $(1+k)^2\,2^{-k/3}$. The attachments contribute at most $M\ell(2p+\ell)$ edges, since each external neighbourhood has size exactly $2p$. Finally $M=O(d+h)$ and $m=O(d+\log(1+h))$. The claim follows, including the matching estimate by the lower bound of Theorem~\ref{thm:edges}.
\end{proof}

\begin{cor}\label{cor:shortconnect}
The conclusion of Proposition~\ref{prop:join} holds for all integers
$r\ge C(d+\log(1+h))$ with a sufficiently large absolute constant $C$.
\end{cor}
\begin{proof}
First the graph of Theorem~\ref{thm:short} has connectivity $2p$. Deleting the external neighbourhood of any attachment gives an upper bound, as the omitted palette colours leave vertices on the other side. Conversely after fewer than $2p$ deletions the remaining palette is a nonempty clique. Every surviving marker joins it directly unless all remaining palette vertices belong to its own pair. In that case at least $2p-2$ vertices have already been deleted in the palette, so at most one marker has been deleted. There are at least three groups with distinguished markers, each containing just one such marker. A surviving distinguished marker from a different group gives a path to the palette. Every test vertex has $2p$ neighbours among the palette vertices and markers in total, and so does every attached vertex. This proves the connectivity claim.

Use Theorem~\ref{thm:short} for $b=1$ and $h+r$ paths. Its $2p$ is at most $C'(d+\log(1+h)+\log(1+r))$ for an absolute $C'$. For $r$ in the stated range the first two terms together cost at most $r/2$ and the last term at most $r/2$, on increasing $C$. Join to a clique of order $r-2p$. The proof of Proposition~\ref{prop:join} now applies verbatim to the path and colouring claims, using the cycle through the palette and one distinguished marker. The order is $O(d(d+h+r))=O(d(r+h))$.
\end{proof}

\section{Bounds in terms of the span itself}\label{sec:relative}

The absolute loss and the ratio of chromatic numbers need not be large in the same graph. In the examples giving the square-root lower bound, the local chromatic number is already of order $\sqrt n$. We give some complementary bounds in terms of the local chromatic number and the independence number. They apply also when the local chromatic number is small.

\subsection{A balanced deletion by disjoint paths}

We use the search forest of Section~\ref{sec:dfs}. Incomparable subtrees are anticomplete, so their independence numbers add. This makes it possible to count independent vertices in place of all vertices in a separator argument.

\begin{lem}\label{lem:balance}
There are at most $h$ disjoint paths in $G$ whose removal leaves every component with independence number at most $\alpha(G)/(h+1)$.
\end{lem}
\begin{proof}
Fix a search forest and write $B=\alpha(G)/(h+1)$. Process a collection of entire rooted subtrees, initially the trees of the forest. A subtree rooted at $v$ always contains $v$ and all its original descendants. If one of the trees under consideration has independence number greater than $B$, choose a deepest vertex $v$ whose rooted subtree has this property. Remove the path from the current root to $v$. Set aside the child subtrees of $v$ as finished, since each has independence number at most $B$. Keep the subtrees hanging off earlier vertices of the path for further consideration. At each step all unremoved trees, finished or still under consideration, are incomparable.

For counting steps, record the original subtree rooted at $v$, including $v$ itself. These recorded subtrees are pairwise incomparable, since further processing takes place only in other branches. Independent sets of size greater than $B$ from each of them together form an independent set of $G$. Hence there are fewer than $h+1$ steps. The removed paths are disjoint, and all surviving components lie in subtrees of independence number at most $B$.
\end{proof}

\begin{prop}\label{prop:balanced}
For all nonempty graphs and integers $h\ge1$,
\[
            \chi(G)\le\pi_h(G)
                     \left(1+\left\lfloor\log_{h+1}\alpha(G)\right\rfloor\right).
\]
\end{prop}
\begin{proof}
Colour the paths given by Lemma~\ref{lem:balance} simultaneously in $\pi_h(G)$ colours. Repeat in every remaining component with a fresh palette of the same size, shared across components. The span bound can only decrease on passing to an induced subgraph. After $i$ rounds each remaining component has independence number at most $\alpha(G)/(h+1)^i$. This becomes strictly less than one after the indicated number of rounds.
\end{proof}

For $h=1$ this is a form of the logarithmic bound for the path-colour problem \cite{rs,cc}. Allowing $h$ paths changes the base of the logarithm. One can also use varying budgets. If $\prod_{i=1}^r(h_i+1)>\alpha(G)$, the same proof gives
\[
                         \chi(G)\le\sum_{i=1}^r\pi_{h_i}(G).
\]
In particular $\chi(G)>r\pi_h(G)$ implies $\alpha(G)\ge(h+1)^r$. The order needed for a large ratio can therefore be quite different from the order needed for a large difference.

\subsection{Comparing single path and cycle spans}

A qualitative equivalence of the boundedness questions for paths and odd cycles is also discussed, via breadth-first levels, in the working report \cite{report}. The following estimates compare the two parameters on the very same graph. We first isolate a fact about ordered vertex sets.

\begin{lem}\label{lem:interval}
Suppose $v_1,\ldots,v_n$ is an ordering of a graph $H$. For every edge $v_iv_j$ with $i<j$ assume that the set $\{v_{i+1},\ldots,v_j\}$ induces a graph of chromatic number at most $r$, where $r\ge1$. Then $\chi(H)\le2r$.
\end{lem}
\begin{proof}
Use the singleton $v_1$ as the first block if the list is nonempty. Once the prefix through $v_t$ has been partitioned, take the largest $j>t$ with an edge into this prefix. Use $v_{t+1},\ldots,v_j$ as the next block. If there is no such $j$ and vertices remain, take just $v_{t+1}$. Each nonsingleton block is contained in the specified interval for an edge, and so is $r$-colourable. The choice of the right endpoint prevents edges from skipping a block. Use one palette of $r$ colours on all odd-numbered blocks and another on the even-numbered blocks.
\end{proof}

\begin{cor}\label{cor:relative}
For every $q\ge2$,
\begin{align}
                  \pi(G)&\le 2\bigl(\psi(G)+2\bigr),\label{eq:pathcycle}\\
                  \pi(G)&\le 2q\max\{1,\psi_{q,1}(G)\}.\label{eq:pathres}
\end{align}
\end{cor}
\begin{proof}
Order the span of a path by its vertices along the path. Each edge either joins consecutive vertices or closes an interval into a cycle. Lemma~\ref{lem:even} bounds the chromatic number on that cycle by $\psi(G)+2$, giving \eqref{eq:pathcycle} by Lemma~\ref{lem:interval}.

For \eqref{eq:pathres} first partition the positions by their residues modulo $q$. Within one residue class retain the original order. Every edge in this class closes a cycle of length one modulo $q$ along the original path. All vertices between its ends in the class lie on that cycle. Each of the $q$ classes therefore satisfies Lemma~\ref{lem:interval} with $r=\max\{1,\psi_{q,1}(G)\}$.
\end{proof}

Consequently for each fixed $q\ge2$ a bound on $\chi$ in terms of $\pi$ alone would give one in terms of $\psi_{q,1}$ alone and conversely, since $\psi_{q,1}\le\pi$. Here a bound as a function of a parameter can always be replaced by its nondecreasing envelope. This implication for all parameter values does not convert a result about one fixed value into a result about any other prescribed value.

The same equivalence holds for fixed packing size $h$ in place of a single cycle. Indeed
\[
                 \psi_{q,1}\le\psi_{q,h}\le\pi_h\le h\pi .
\]
The last inequality follows by using separate colour sets on the paths. Combining the two preceding results also gives an explicit order-dependent estimate
\[
 \chi(G)\le 2(\psi(G)+2)
                    (1+\floor{\log_2\alpha(G)})
\]
for nonempty graphs. The dependence on $\alpha(G)$ remains substantial when $\psi(G)$ is fixed.

\section{Covering radius and the role of the tests}\label{sec:comparison}

What goes wrong if one omits the tests from the construction? We close by isolating their effect on the exact colouring problem. Write
\[
             \rho=\max_{y\in\{0,1\}^p}\min_{x\in\C}\Ham(x,y)
\]
for the covering radius of a binary code $\C$ of length $p$. See Cohen, Honkala, Litsyn and Lobstein \cite{cover} for background. Consider the graph of Section~\ref{sec:graph} with equal clique sizes $\ell$, keeping the same labels $\C$ for the cliques but removing all test vertices. Denote this graph by $G^-$.

\begin{prop}\label{prop:cover}
With these conventions,
\[
                     \chi(G^-)=2p+(\ell-\rho)_+ .
\]
\end{prop}
\begin{proof}
This is the covering-radius calculation of Chen \cite{chen}, written to include the case $\ell\le\rho$. Choose a word $y$ attaining the maximum in the definition of $\rho$. It can be used to colour $Z$ in the palette without any condition on $y$. Each clique then has at least $\rho$ available palette colours, and $(\ell-\rho)_+$ common extra colours suffice. Conversely in any colouring with $2p+t$ colours, fill the exceptional positions as in \eqref{eq:cost}. The resulting word has distance at most $\rho$ from some $x\in\C$. By \eqref{eq:cost} at most $t+\rho$ colours can be used on $Q_x$. This proves the equality.
\end{proof}

For a code with at least two words and minimum distance $\delta$ one always has $\rho\ge\floor{\delta/2}$. Take two words at distance $\delta$ and move $\floor{\delta/2}$ steps along a shortest sequence of bit changes from the first to the second. Every other word has distance from this intermediate point at least $\delta-\floor{\delta/2}$ by the triangle inequality with the first word.

Consequently all the examples of Theorem~\ref{thm:cal} satisfy
\[
                         \chi(G-U)=2p .
\]
In fact $\delta\ge3\ell$ before trimming, so Proposition~\ref{prop:cover} gives a palette colouring even with all original clique sizes. The palette itself persists after trimming. The code used here, if judged solely by the covering-radius calculation, would give zero loss. Its useful property is instead the implication
\[
  \text{few extra colours}\ \Longrightarrow\
  \text{few failed tests}\ \Longrightarrow\
  \text{small distance from some label}.
\]
The first implication depends on the edges between test vertices. The second comes from repair. This explains why the restricted bounds in Section~6 of Chen \cite{chen} on the exponent from a covering-code implementation do not limit the exponent obtained here.

\subsection{Questions}

The first numerical question is whether either quotient
\[
                   F_\pi(N)/\sqrt N,\qquad F_\psi(N)/\sqrt N
\]
converges. Do the upper limits coincide? The same examples give the lower bounds here, while the estimate on the other side uses an additive loss of two on an even cycle and a connectivity threshold. Corollary~\ref{cor:ratio} suggests looking separately at graphs with small span compared with their chromatic number.

The second question concerns the range $\log(b)/d\to\infty$ in the walk problem. Is the least order comparable to $bd(d+\log(b+1))+dh$ with absolute constants throughout? For $d=1$ one can use both counts of Lemma~\ref{lem:cut} on the same graph. When $d$ grows, repeated independent set deletions can change the critical subgraph and the cut at every step. The component sizes in one cut do not immediately give a bound on the number of independent vertices available at later steps.

Finally, a bound on $\chi$ for fixed $\psi$ would require a different estimate from the order-dependent ones here. For example the construction of Theorem~\ref{thm:cal} already has a clique of order at least $4P_0$, tending to infinity with $d$. It leaves open both the general problem of Erd\H{o}s and Hajnal and the special question of Gy\'arf\'as for paths of span at most three.

\end{document}